\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,
  urlcolor=purple,filecolor=purple]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P_*}
\newcommand{\EE}{\mathbb E_*}
\newcommand{\eps}{\varepsilon}
\newcommand{\dif}{\mathbin{\triangle}}
\newcommand{\one}{\mathbf 1}
\newcommand{\len}[1]{\lvert #1\rvert}

\newcommand{\comp}{\mathcal G}
\newcommand{\realset}{\mathcal F}

\newcommand{\rate}{n^{-2}\log^5(2+n)}
\newcommand{\arctest}{\mathcal E}
\newcommand{\arc}{\mathbb R/\mathbb Z}
\DeclareMathOperator{\Ber}{Ber}
\allowdisplaybreaks
\hypersetup{pdftitle={Digit Laws for Record Inverse Histories of the Collatz Map},
  pdfauthor={Yakun Wang},
  pdfkeywords={Collatz map, Syracuse map, inverse histories, record increments,
  parity words, joint equidistribution, random walk bridges}}
\title{\Large\bfseries\MakeUppercase{Digit Laws for Record Inverse Histories}\\
  \MakeUppercase{of the Collatz Map}}
\author{Yakun Wang\\[-2pt]\small\href{mailto:yakunw19@gmail.com}{\texttt{yakunw19@gmail.com}}}
\date{\small 26 December 2026}
\begin{document}
\maketitle\vspace*{-2.25\baselineskip}
\begin{abstract}
Among odd starts that reach the same odd endpoint in at most
$n$ accelerated Collatz steps, compare the intercepts in their
affine formulas. A history of length $n$ sets a record if it
maximizes the intercept and strictly improves the previous maximum.
We count records whose total number of divisions by two is in a
fixed, sufficiently wide band about $n\log_2 3$. Every interval of
length $3^n$ on the positive half-line contains
$\asymp 3^{\theta n}n^{-3/2}$ such starts, where $\theta$ is the
binary entropy of $\log_3 2$.
For a uniform choice of these starts, each string of $m$ shortcut
parities following the endpoint has probability
$2^{-m}(1+O(n^{-1/2}\log^5 n))$, uniformly for $m\le cn$ with
some $c>0$.
One can shorten the interval by an exponential factor, prescribe
a ternary residue and fix separated internal binary digits of the
start, all within a common linear precision budget. Two comparisons
with competing histories retain the volume of an exponentially
small digit cell in the error bound. We also prove an intercept
tail estimate, exponential bounds for record survival up to the
available precision and for failure of descent over a prescribed
range of later odd steps, and a formula for the sum of logarithmic
increments over a truncated range of least representatives.
The Lean~4 formalization covers all numbered results and takes two
external Diophantine theorems as explicit inputs where needed.%
\footnote{See \texttt{critical-records} in
\url{https://github.com/wyakun/collatz-papers}.}

\end{abstract}

\section{A record and the next parity word}\label{sec:results}

Suppose that a positive odd integer $x$ reaches an odd integer $y$
in $n$ accelerated Collatz steps. Other odd starts may reach the
same endpoint in at most $n$ such steps. We select $x$ by comparing the additive
terms in their affine formulas. We then ask how much this selection
tells us about the parities \emph{after} $y$.

Write
\[
 T(x)=\begin{cases}x/2&x\text{ even},\\(3x+1)/2&x\text{ odd},\end{cases}
 \qquad U(x)=\frac{3x+1}{2^{v_2(3x+1)}}\quad(x>0\text{ odd}).
\]
The gap word $A=A_n(x)=(a_1,\ldots,a_n)$ lists the successive
exponents of two in the formula for $U$. Its duration is
$S=S_n(x)=a_1+\cdots+a_n$. Put
\[
 y=U^n x=T^S x=G(A)x+M(A), \qquad G(A)=3^n2^{-S}.
\]
Starting from zero, apply $h\mapsto(3h+1)/2^{a_i}$ in order to
obtain the intercept $M(A)$. For a positive odd $y$ let $H_n(y)$
be the greatest intercept among all paths to $y$ of at most $n$
odd steps, including the empty path. At fixed $y$, maximizing $M$
is equivalent to maximizing the accumulated correction to
multiplicative growth. Indeed, on a path from $x$ of length $k$,
\begin{equation}\label{eq:correction}
  \sum_{j=0}^{k-1}\log\left(1+\frac{1}{3U^j x}\right)
       =\log\frac{y}{y-M}.
\end{equation}

For $n\ge1$ we say $x$ sets an \emph{intercept record} at depth $n$
if $M(A)=H_n(y)>H_{n-1}(y)$. On a record put
$g_n(x)=(M(A)-H_{n-1}(y))/G(A)$, and put $g_n(x)=0$ otherwise.
Write $h_n(x)=M(A)$ and
\[
 R_n(t;x):\quad M(A)=H_n(y)>H_{n-1}(y),\qquad g_n(x)\ge t .
\]
At $t=0$ we still require a strict record. Section~\ref{sec:history}
proves attainment, shows that this condition depends only on the word
and explains why a later record forces all preceding records. Write
$R_n(t)$ for the corresponding family of words and $R_n=R_n(0)$.

We call a duration critical when $S- n\log_2 3$ is bounded,
so that $\log G(A)$ is bounded. We use
\[
 \rho=\log_2 3,\qquad \pi=1/\rho,\qquad
 \theta=-\pi\log_2\pi-(1-\pi)\log_2(1-\pi),\qquad \lambda=3^{\theta-1}<1.
\]
All other logarithms are natural unless indicated. Let
$\mathcal S_n(D)=\{S\in\N:|S-\rho n|\le D\}$, and let $N_{n,S}(t)$
count the words in $R_n(t)$ of duration $S$. Define
\[
 \Lambda_{n,t}(D)=\sum_{S\in\mathcal S_n(D)}2^{-S-1}N_{n,S}(t),\qquad
 B_n^*=3^{\theta n}n^{-3/2},\qquad e_n=n^{-1/2}\log^5(2+n).
\]
For fixed $n\ge1$ the records in this band have natural density
$\Lambda_{n,t}(D)$ among all positive integers. Each word gives a
single class modulo $2^{S+1}$ by Lemma~\ref{lem:code}. The extra
factor $1/2$ imposes odd output.

\subsection{Translated intervals}

There are absolute constants $D_0>0$ and $0<t_0\le1/3$ common to
the four theorems below. Fix $D\ge D_0$ and $0<\alpha<1/4$.
Our bounds are uniform for $0\le t\le t_0$ and for all the
specified residues and strings. Thresholds for $n$ may depend on
the fixed parameters.

A starting condition consists of an interval $[Z,Z+Y)$,
with real $Z\ge0$, $Y>0$, a congruence $x\equiv a\bmod 3^h$, and prescribed
binary digits of $x$ in positions $[b_i-q_i,b_i)$, counted from
position zero. Here $0\le q_i\le b_i$, and the $b_i$ are separated
from one another and from zero by at least $\alpha n$. Require
$b_i+\alpha n\le S$ for every $S\in\mathcal S_n(D)$. Write
$Q=\sum_i q_i$ and allow both $h=0$ and an empty list of digits.

Let $\mathcal P$ consist of the odd positive integers satisfying the
starting condition, $S_n(x)\in\mathcal S_n(D)$ and $R_n(t;x)$.
For $y=U^n x$ and a binary string $\omega$ of length $m$, let
$\mathcal P_\omega$ be the subset on which $Ty,\ldots,T^m y$
have parities $\omega$, in that order. The empty string gives
$\mathcal P$ itself.

\begin{theorem}[Translated integer law]\label{thm:integer}
There are $v,\delta>0$, depending only on $\alpha$, such that if
\begin{equation}\label{eq:precision}
 \rho h+Q+m+1+(\rho n-\log_2Y)_+\le vn,
\end{equation}
then, as $n\to\infty$, uniformly in the starting condition, $t$ and $\omega$,
\begin{equation*}\tag{I$^+$}\label{eq:Iplus}
 \#\mathcal P_\omega
 =\frac{Y\Lambda_{n,t}(D)}{3^h2^{Q+m}}\big(1+O_{D,\alpha}(e_n)\big).
\end{equation*}
For all sufficiently large $n$, all these sets are nonempty and
\begin{equation}\label{eq:conditional-tail}
 \frac{\#\{x\in\mathcal P_\omega:h_n(x)>H\}}{\#\mathcal P_\omega}
       \ll_{D,\alpha} H^{-\delta}\qquad(H\ge1).
\end{equation}
\end{theorem}

\begin{theorem}[Record mass]\label{thm:band}
For each sufficiently large $n$ there is an $s\in\mathcal S_n(D_0)$
such that $N_{n,s}(t_0)\gg B_n^*$. Consequently, for fixed
$D\ge D_0$, uniformly in $0\le t\le t_0$,
\begin{equation}\label{eq:band}
 \sum_{s\in\mathcal S_n(D)}N_{n,s}(t)\asymp_D B_n^*,
 \qquad \Lambda_{n,t}(D)\asymp_D \lambda^n n^{-3/2}.
\end{equation}
\end{theorem}

For example, take no prescribed digits and fix $\alpha=1/8$.
For any real $d\ge0$ put $Y=3^n2^{-d}$. If $m+1+d\le vn$, every
interval $[Z,Z+Y)$ with $Z\ge0$ contains $\asymp_D 2^{-d}B_n^*$
odd starts satisfying the duration and record conditions.
For a uniform choice from these starts each subsequent string of
length $m$ has probability $2^{-m}(1+O_D(e_n))$. Both $d$ and
$m$ can be proportional to $n$. The coefficient
$\Lambda_{n,t}(D)$ depends on $n$. We do not evaluate a limiting
constant.

\subsection{What a digit test reveals about a record word}

A gap word of duration $S$ has an input string of $S$ shortcut
parities, starting at $x$ and ending just before $y$. Write
$C(A)=2^S M(A)$, an integer. For $b\ge1$ put
\[
 \Theta_{q,b}(C)=2^{-b}[-3^{-q}C]_{2^b}\in\arc ,
\]
where brackets take the least nonnegative residue. Fix $C_0\ge3$. For $1\le i\le r$
choose integers $1\le b_i\le C_0n$, $0\le h'_i\le C_0n$ and arcs
$I_i$ of positive length $w_i$. Set $l_0=0$, $l_i=\min(b_i,S)$
and require $l_i-l_{i-1}\ge\alpha n$. Write
\begin{equation}\label{eq:cell}
 \arctest=\bigcap_{i=1}^r
   \{\Theta_{n+h'_i,b_i}(C(A))\in I_i\},\qquad w=\prod_{i=1}^r w_i .
\end{equation}
Either endpoint may be included. An empty list has volume one.
The number of tests is bounded in terms of $\alpha$.
For $h'_i=0$ and $b_i\le S$, the tested coordinate is
$[x]_{2^{b_i}}/2^{b_i}$ for every realization $x$. Only the last cut can exceed $S$.

For each $S$ in the band choose such a cell $\arctest_S$.
The tests may vary with $S$ but their product length $w$ is common.
Put $p=\lfloor\alpha n/4\rfloor$. Let $F$ be any event on the
duration and the first and last $p$ bits of the input string.
Write $N_{n,S}(t;F)$ for the number of words counted by $N_{n,S}(t)$
that satisfy $F$.

\begin{theorem}[Stability of the first and last bits]\label{thm:reserve}
There is a $c=c(\alpha,C_0)>0$ such that for $w\ge2^{-cn}$,
uniformly in $F$,
\begin{equation}\label{eq:reserve}
 \sum_{S\in\mathcal S_n(D)}
 \left|N_{n,S}(t;F\cap\arctest_S)-wN_{n,S}(t;F)\right|
 \ll_{D,\alpha,C_0} w e_n\sum_{S\in\mathcal S_n(D)} N_{n,S}(t).
\end{equation}
Under the uniform law on all record words in the band with margin
at least $t$, the probability of passing the cell is $w(1+O(e_n))$.
Conditioning on this success changes the joint law of the duration
and the two strings of $p$ bits by $O(e_n)$ in total variation.
\end{theorem}

The error in \eqref{eq:reserve} is measured against the entire
band. Its factor $w$ is essential for the conditional assertion.
Corollary~\ref{cor:local} gives a local estimate at every duration
and every $0\le t\le1/3$, allowing a larger class of observations.

\subsection{How long can the record last?}

\begin{theorem}[Remaining lifetime and descent]\label{thm:orbits}
Equip $\mathcal P$ with uniform probability under
\eqref{eq:precision}. For some $c_1>0$ and every integer $k\ge1$,
\begin{equation}\label{eq:life}
 \Pr\{\exists j\ge k:R_{n+j}(0;x)\}
 =\Pr\{R_{n+k}(0;x)\}
 \ll_{D,\alpha} e^{-c_1\min(k,m+1)} .
\end{equation}
Fix $0<\eta<2-\rho$ and $2(\rho+\eta-1)<\sigma\le2$.
For some $c_2>0$ and all integers $1\le J\le k$ with $\sigma k\le m$,
\begin{equation}\label{eq:fall}
 \Pr\{\exists j\in[J,k]:U^{n+j}x\ge 2^{-\eta j}x\}
     \ll_{D,\alpha,\eta,\sigma} e^{-c_2 J}.
\end{equation}
There is no restriction on the later duration in \eqref{eq:life},
or on later records in \eqref{eq:fall}.
\end{theorem}

The sample in both estimates is selected before prescribing the
future string. To control a record $k$ odd steps later we can test
survival on just $k-1$ free bits. The first bit, at $y$, is known.
For descent we estimate the probability of too many odd steps in
too little time. Taking $\sigma=2$ allows us to see the entire
string needed for this test. For smaller $\sigma$ we allow every
unobserved bit of the test to be one. In both estimates we control
the current intercept by \eqref{eq:conditional-tail}.

Section~\ref{sec:energy} sums the logarithmic increment over the
least positive starts of record words. On a range of consecutive
dyadic intervals it gives a main term with a computable coefficient
and an exponential bound for the contribution still present $k$
steps later. Over a complete ternary period, after removing the
row of the fixed point, the total increment is
$\gg\lambda^n/\sqrt n$.

\subsection{Other selections at a common endpoint}

A close comparison is the inverse-minimal family of
Weaver~\cite{minima,ballot}. For a word $A$ the inverse function is
\[
       y\longmapsto y/G(A)-M(A)/G(A).
\]
For large endpoints in a fixed class, the affine comparison
of \cite[Lemma 2]{ballot} maximizes $G$ first, then $M/G$.
The all-prefix family $\mathcal I_n$ in that paper imposes this
comparison for sufficiently large realizations, and also requires
expanding forward prefixes. The rate in \cite{ballot} for odd Haar
mass is the same exponential rate $\lambda$ as in \eqref{eq:band}.
The orders on histories are different, even for expanding paths.

For example, the word $(1,1,1,1,2,2,3)$ takes $543$ to $581$ and
every nonempty prefix has gain greater than one. At that endpoint
\[
 H_6=809/1024 < H_7=2347/2048=M(A).
\]
The one-step predecessor $387$ has gain $3/2>2187/2048=G(A)$,
so this record fails the large-endpoint comparison. Conversely
$(1,1,1,1,1,1,2,3,1,3)$ takes $51327$ to $92495$ and wins the
gain-first comparison through depth ten. Any competitor beating
one of its prefixes would also beat the full word after the common
suffix was appended. Hence the gain-first comparison holds at every prefix.
Its nonempty prefixes also have gain greater than one.
The full gain is $59049/32768$, but the intercept
$68137/32768$ is below $H_9(92495)=2471/1024$.
The exact comparisons, including the quantifier over all legal
competitors, are verified in Lean. Example~\ref{ex:equal} below
illustrates why one must also compare words of equal length.

Other comparisons concern the clock and the competitors.
Weaver~\cite[Section 5.4]{occupation} uses reciprocal-square
weights and tests against the complete orbits of a bounded set of
small starts. In \cite[Theorem 1]{meeting} the first encounter
with an orbit from a smaller positive integer gives a survival
density of order $2^{(\theta-1)j}(j+1)^{-3/2}$ at shortcut time
$j$. We use odd depth, compare with every history of bounded
depth at the given endpoint and require a strict improvement of
the intercept. The lower bound in Section~\ref{sec:band} shares
two ideas with \cite{ballot,occupation}, a critical bridge and
a bound on the number of words per endpoint class. Our use of
a difference of two tables produces a positive normalized margin
at a depth from which we can return to the prescribed $n$.

\subsection{Digit laws and the method of proof}

Parity coding relates an initial shortcut string to a single
dyadic residue class, as in the stopping-time work of
Terras~\cite{terras} and Everett~\cite{everett}.
Geometric gaps and their ternary images occur in the work of
Tao~\cite{tao} and Rees~\cite{rees}. For unrestricted
positive compositions, \cite{B} gives joint relative estimates
at linear precision and includes a translated integer law at a
given count and duration. The intercept comparison in the present
paper selects a small subset of that count slice. The record
condition can change under a single exchange of adjacent bits.

For other choices of the subset, \cite{excursions,bands}
estimate source characters under excursion and height constraints.
The compression estimate of \cite[Theorem D]{compression} controls
joint atoms. Variable precision for selected sources in arbitrary
intervals and character estimates at a selected endpoint appear
in \cite{coupling,endpoint}. Sharma~\cite[Theorem 13.1]{sharma}
treats multiplicative non-descent with nonnegative weights by
counting complete cylinders. An error proportional to $3^n$ divided
by the interval length would not tend to zero at the lengths used
in our example. Here \eqref{eq:Iplus} concerns individual strings,
including exponentially unlikely strings, after comparison with
other paths. The cited rStation papers are identified by their
public versions.

We first estimate the probability that the intercept stays
above a fixed positive threshold while the walk ends near zero. This permits a deep minimum
of the log gain, with an exponential penalty for its depth.
Section~\ref{sec:band}
uses this estimate to prove Theorem~\ref{thm:band}, independently
of the digit laws. In Sections~\ref{sec:blocks} and~\ref{sec:proxy}
we choose matched pairs of adjacent positions and construct an
event constant under their exchanges. The free-block theorem of
\cite{B} applies to this event. The main problem is to control
its disagreement with the actual record condition inside a
prescribed cell.

A competing history may have a different duration and may use
fewer odd steps. We first cut the two histories to equal odd
depth, then align them in shortcut time. For the alignment we
adapt Weaver's argument with predictable disagreements and long
runs of agreement~\cite[Section 6 and Appendix A]{saved}.
Here one must handle a competitor from which a prefix has already
been removed. If a meeting is forced, we propagate it to an odd
time, restore that prefix and cancel a common suffix. When the histories stay
apart, the comparison changes the very digits under test.
Section~\ref{sec:align} returns the tests to independent blocks
after this second change and retains the factor $w$ in the error.
This proves \eqref{eq:reserve} and the tail estimate needed in
Section~\ref{sec:starts}. The descent bound concerns a selected finite sample. It
leaves open the question of descent for every positive integer.

\section{Inverse histories and the two clocks}\label{sec:history}

\subsection{From gaps to bits}

A word $A=(a_1,\ldots,a_n)$ of positive integers specifies the times
$S_i=\sum_{j=1}^i a_j$ at which the shortcut orbit is odd, with
$S_0=0$ and $S=S_n$. The input string has length $S$ and ones at
$S_0,\ldots,S_{n-1}$. We require an odd output at time $S$.
Write $A|_i$ for the prefix with $i$ gaps.

For any binary string $B$ let $d(B)$ and $k(B)$ count its bits and
ones, respectively. If the ones occur at $p_0<\cdots<p_{k-1}$, set
\[
 C(B)=\sum_{i=0}^{k-1}3^{k-1-i}2^{p_i},\qquad
 G(B)=3^k2^{-d},\qquad M(B)=2^{-d}C(B),\qquad T_B=3^{-k}C(B).
\]
Use the same notation for a gap word and its input string.
The subscript in $T_B$ denotes the normalized intercept.
For a concatenation $PQ$ we have
\begin{align}
 C(PQ)&=3^{k(Q)}C(P)+2^{d(P)}C(Q),\label{eq:conc}\\
 M(PQ)&=G(Q)M(P)+M(Q),&
 T_{PQ}&=T_P+T_Q/G(P).\label{eq:comp}
\end{align}
Here and below, $\len A$ counts gaps when $A$ is a gap word.
If $x$ realizes $B$, then $2^dT^d x=3^k x+C(B)$, by induction on $d$.

\begin{lemma}[Realizations and endpoints]\label{lem:code}
A length-$d$ binary string determines one input class modulo $2^d$,
and these classes are distinct. At fixed $d,k$, the integer $C(B)$
determines $B$. The positive odd realizations of $A$ are exactly the
positive members of
\[
 x\equiv (2^S-C(A))3^{-n}\pmod{2^{S+1}} .
\]
Their odd endpoints form one positive odd class modulo $2\cdot3^n$.
\end{lemma}
\begin{proof}
Two inputs with the same first parity have $T$-images congruent
modulo $2^j$ precisely when they agree modulo $2^{j+1}$.
Induction gives the assertion about input classes by counting.
The first one of a nonzero string occurs at $v_2(C(B))$. Subtract
its summand and iterate to recover the other positions.
The congruence for $x$ gives the input class of the specified bits
after reduction modulo $2^S$, by the affine identity and the oddness
of $3^n$. The extra bit forces odd output. Increasing $x$ by
$2^{S+1}$ increases the endpoint by $2\cdot3^n$. Conversely, a
positive odd endpoint in this class gives an integral inverse at
each step, since divisibility by $3^n$ in $2^S y-C(A)$ implies
the successive divisibilities by $3$ from the last gap backwards.
An integral inverse $(2^a y-1)/3$ is positive and odd.
\end{proof}

Denote the least positive odd realization by $X(A)$. A calculation
with a competitor will always use the same actual endpoint on both
sides. In particular, replacing an endpoint by its class is permitted
only after verifying the depth needed for that replacement.

\subsection{The intercept table}

For a positive odd $y$ let $H_r(y)$ be the largest $M(D)$ over
histories $D$ ending at $y$ with at most $r$ gaps. Include the empty
history with intercept zero. To see
\eqref{eq:correction}, multiply the factors on a path $D$ from
$x$ to $y$. Their product is $y/(G(D)x)=y/(y-M(D))$, a strictly
increasing function of $M(D)$ for fixed $y$.

\begin{lemma}[The finite recursion]\label{lem:bell}
The table $H_r$ depends only on $y\bmod 3^r$. Its entries are
attained and are at most $(3/2)^r-1$. Starting with $H_0=0$, one has for $r\ge1$
\[
 H_r(y)=\max\left(\{0\}\cup
 \left\{\frac{1+3H_{r-1}((2^ay-1)/3)}{2^a}:
  1\le a\le r+2,\quad 2^ay\equiv1\pmod 3\right\}\right).
\]
If $r\ge1$ and $3\nmid y$, then $H_r(y)\ge1/4$.
\end{lemma}
\begin{proof}
The update $h\mapsto(3h+1)2^{-a}$ gives the upper bound by induction.
If $3\mid y$ there is no nonempty history. Otherwise one of $a=1,2$
is legal. For $a\ge r+3$ the upper bound at depth $r-1$ gives a
value at most $(3(3/2)^{r-1}-2)2^{-a}<1/4$. This proves the
finite recursion and attainment. For each legal last gap the preceding
endpoint modulo $3^{r-1}$ is determined by $y\bmod 3^r$.
Induction proves the period assertion.
\end{proof}

\begin{definition}[Intercept record]\label{def:record}
A gap word $A$ of length $n\ge1$ sets an \emph{intercept record} if
\[
 R_n:\qquad M(A)=H_n(y)>H_{n-1}(y).
\]
Its margin is $g_n=(M(A)-H_{n-1}(y))/G(A)$ on $R_n$ and zero
otherwise. For $0\le t\le1/3$ put $R_n(t)=R_n\cap\{g_n\ge t\}$.
These definitions are independent of the chosen realization.
\end{definition}

\begin{lemma}[Uniqueness and inheritance]\label{lem:prefix}
At a positive table increment the winning word is unique.
Every nonempty prefix of a word in $R_n(t)$ satisfies the same
record condition at its own length and threshold $t$. In particular,
writing $h_i=M(A|_i)$, we have
\[
 0\le g_n\le1/3,\qquad R_n\ \Longrightarrow\
       h_i\ge1/4\quad (1\le i\le n).
\]
\end{lemma}
\begin{proof}
A winner has length $n$. Since $C(A)$ is odd, equality of
intercepts forces equal durations, and Lemma~\ref{lem:code} gives
uniqueness. Appending a common suffix multiplies the difference of
intercepts by its gain and multiplies the reference gain by the same
factor. Thus a competitor preventing a prefix record, or making its
margin too small, would do the same to the whole word. Removing the
first gap of $A$ gives a competitor with intercept $M(A)-G(A)/3$.
This proves the margin bound. Each nonempty prefix ends at a unit
modulo $3$, so Lemma~\ref{lem:bell} gives the lower bound on $h_i$.
\end{proof}

For use below call $D$ a \emph{veto} of $A$ if it ends at the same
$y$ and satisfies one of the following conditions.
\begin{equation}\label{eq:veto}
 \begin{array}{ll}
 \len D<n & M(D)\ge M(A)\ \text{or}\ M(D)>M(A)-tG(A),\\
 \len D=n & M(D)>M(A).
 \end{array}
\end{equation}
Thus failure of $R_n(t)$ is equivalent to existence of a veto.
The first weak inequality matters at $t=0$. Exactly attaining a
positive margin is allowed.

\begin{example}[A loss at equal depth]\label{ex:equal}
Consider $A=(2,1,2,1,2,1,4,2,1,1,2,1)$ with $X=1366009$ and
$y=692327$. At time eleven the endpoint is $y'=461551$ and
the recursion in Lemma~\ref{lem:bell} gives
\[
 H_{10}(y')=\frac{298829}{131072}<
 H_{11}(y')=M(A|_{11})=\frac{1254365}{524288}.
\]
Thus every nonempty proper prefix sets a record. At the last step
we find
\[
 H_{11}(y)=\frac{1027559}{262144}<
 M(A)=\frac{4287383}{1048576}<
 H_{12}(y)=\frac{602353}{131072}.
\]
The equal-depth winner $(1,1,1,1,1,1,1,2,3,1,1,3)$
starts at $170751$. The full word beats every shorter history
and still fails to set a record.
\end{example}

\paragraph{Simultaneous comparison of inverse functions.}
For clarity we justify the large-endpoint interpretation used in
Section~\ref{sec:results}. The following elementary threshold is
enough at fixed depth. For a reference history of length $n$ and
duration $S$, take
\[
                  y\ge (2^S+1)(3/2)^n .
\]
All odd endpoints in the same class modulo $3^n$ admit the same
histories of depths at most $n$ by Lemma~\ref{lem:code}. A rival
of depth $k\le n$, duration $d$ and intercept $b$ starts at
$3^{-n}F(y-b)$ with $F=2^d3^{n-k}\in\N$. The reference has
$F_0=2^S$. If $F>F_0$, then
\[
 F(y-b)\ge (F_0+1)(y-b)>F_0 y
\]
by $0\le b<(3/2)^n$. If $F<F_0$, interchange the roles, since
the same threshold suffices with $F$ in place of $F_0$.
For $F=F_0$ the larger intercept gives the smaller start.
Thus maximizing the gain and then the intercept is equivalent to
minimizing the start, simultaneously over all durations of rivals.
A better gain or a better intercept at equal gain persists on
appending a common suffix. This also proves the prefix assertion
for the second example in Section~\ref{sec:results}.

\subsection{Critical mass}

Keep $\rho,\pi,\theta$ from Section~\ref{sec:results} and set
$p_*=-\log_2(1-\pi)>1$.
Under $\PP$ a string of $d$ independent $\Ber(\pi)$ bits with $k$
ones has mass $\pi^k(1-\pi)^{d-k}$. A gap word with $n$ positive
independent geometric gaps of parameter $\pi$ has mass
$\pi^n(1-\pi)^{S-n}$. These masses agree on the input strings.
Indeed, fixing the initial one in the gap process removes one factor
$\pi$ and the stopping one supplies it again. Thus at fixed $S$ we
work in the unconditioned bit space, retaining the indicators of
the first one and the total count. Uniformly for $\len{S-\rho n}\le D$,
\begin{equation}\label{eq:mass}
        \pi^n(1-\pi)^{S-n}\asymp_D 3^{-\theta n}.
\end{equation}

Let $P_j$ count ones before bit $j$ and put
\[
 V_j=P_j\log3-j\log2,\qquad W_i=V_{S_i},\qquad
 h(j+1)=(3^{\eps_j}h(j)+\eps_j)/2.
\]
With $h(0)=0$ one has $h(S_i)=h_i$ and
\begin{equation}\label{eq:path}
 G(A|_i)=e^{W_i},\qquad T_A=\tfrac13\sum_{i<n}e^{-W_i}.
\end{equation}
Within a gap the walk rises once and then decreases, and $h$ decreases
after the first bit. Consequently a constant lower bound on the $W_i$, including
$W_0$, holds at every bit time. For $h$ the lower bound at the
noninitial gap endpoints suffices for every positive bit time.

\section{Critical bridges with a lower barrier on the intercept}\label{sec:tools}

The height of the critical walk can be negative even while the
intercept stays above a fixed positive threshold. We need a local
bound that charges for a deep minimum and retains the full bridge
factor. We work on a finite string throughout. In this section
$h(i)$ starts at a specified $h\ge0$ and follows the bit update
of Section~\ref{sec:history}. Set
\[
 L_i=V_i/\log3=P_i-i\pi,\qquad a_j^*=(1+j)^{-3/2},\qquad
 \mathcal H_j(h)=\{h(i)\ge a\ (1\le i\le j)\}.
\]
Fix any $a>0$. Constants may depend on $a$. We will use $a=1/16$
for orbits of records.

\subsection{A local bound for the walk}

\begin{lemma}[Local ballot estimates]\label{lem:plain}
For $x,y\ge0$ and $j\ge0$,
\begin{equation}\label{eq:ballot}
 \PP\{\min_{i\le j}(x+V_i)\ge0,\ x+V_j\in[y,y+1]\}
      \ll (1+x)(1+y)a_j^* .
\end{equation}
The same estimate holds with $W$ in place of $V$ and $j$ counting
gaps. For $L$ with a half-open interval $[y,y+1)$, a valid upper
bound is $C_*(x+1)(y+2)a_j^*$, where
$C_*=72/(\pi(1-\pi))^3$.
\end{lemma}
\begin{proof}
At a prescribed terminal value $b\ge0$ of $x+L_j$ the bound is
$C_*(x+1)(b+1)a_j^*$ by \cite[Lemma 3.8]{D}. The possible
values are spaced by one. Rescaling by $\log3$ costs a constant.
In gap time a unit interval for $x+W_j$ admits a bounded number
of durations $S_j$ since their heights are spaced by $\log2$.
At each duration the bit and gap masses agree, and a lower
barrier at all gap endpoints holds also between them. Finally
$S_j\ge j$. The empty word gives the case $j=0$.
\end{proof}

We will use
\begin{equation}\label{eq:conv}
  \sum_{i=0}^j a_i^*a_{j-i}^*
     \le 16a_j^*\sum_{i\ge0}a_i^* .
\end{equation}
For $2i\le j$ one has $a_{j-i}^*\le8a_j^*$, and the other half
of the sum follows by reflection.

\subsection{The first downcrossing}

For $R\ge0$ let $\sigma$ be the first time $L_i<-R$, with no
crossing assigned the value $+\infty$. If $\sigma=j$ then
$-R-1<L_j<-R$, since each downward step has size $\pi<1$.
The path up to and including time $j$ stays above $-R-1$.
Lemma~\ref{lem:plain} with
starting height $R+1$ and terminal interval $[0,1)$ gives
\begin{equation}\label{eq:drop}
 \PP(\sigma=j)\le 2 C_*(R+2)a_j^*.
\end{equation}

\begin{lemma}[Intercept at a first crossing]\label{lem:visit}
There is an absolute $C_1$ such that for $j\ge1$,
\begin{equation}\label{eq:hitmoment}
 \EE[h(j)\one_{\{\sigma=j\}}]\le
  3^{-R}h\,\PP(\sigma=j)+C_1(1+R)a_j^* .
\end{equation}
\end{lemma}
\begin{proof}
The affine update gives
\begin{equation}\label{eq:heightflow}
 h(j)=3^{L_j}h+\tfrac13\sum_{i<j}\eps_i 3^{L_j-L_i}.
\end{equation}
Fix $i<j$. On $\sigma=j$ put $x=R+L_i\ge0$. Given the first
$i$ bits that stay above $-R$, the remaining $j-i$ bits must
cross below $-x$ for the first time on their last step.
Their probability is bounded by \eqref{eq:drop} with $x$ in
place of $R$. In the bin $l\le x<l+1$ the multiplier
$3^{L_j-L_i}$ is at most $3^{-l}$. The mass of eligible
prefixes in that bin is at most $C_*(R+1)(l+2)a_i^*$.
Consequently
\[
 \EE[3^{L_j-L_i}\one_{\{\sigma=j\}}]
 \le 2 C_*^2(R+1)a_i^*a_{j-i}^*
       \sum_{l\ge0}(l+3)^2 3^{-l}.
\]
Use $\eps_i\le1$ and \eqref{eq:conv}. This keeps the factor
$a_j^*$ in the bound for the intercept at the crossing.
\end{proof}

\subsection{A loss at each restart}

Choose $R=r_*\pi$ with $r_*$ a positive integer. Put
$K_R=1+C_1(1+R)\sum_{j\ge0}a_j^*$. For every horizon $N$,
Lemma~\ref{lem:visit} gives
\[
  \EE[h(\sigma)\one_{\{\sigma\le N\}}]\le 2^{-r_*}h+K_R,
\]
where the expectation denotes a finite sum over crossing times.
Fix $r_*\ge2$ so large that $4K_R2^{-r_*-1}<a$.
Set $q=(1-\pi)^{r_*+1}$ and $\Phi(h)=2K_R/q+h$.

\begin{lemma}[Contraction at a crossing]\label{lem:contraction}
There are $0<\gamma<1$ and $C_R<\infty$ such that, with
\[
 p_j(h)=\EE\!\left[\Phi(h(j))
             \one_{\{\sigma=j\}\cap\mathcal H_j(h)}\right],
\]
we have for every $h\ge0$ and every $N$
\begin{equation}\label{eq:contraction}
 \sum_{j=1}^N p_j(h)\le\gamma\Phi(h),\qquad
 p_j(h)\le C_R a_j^*\Phi(h).
\end{equation}
\end{lemma}
\begin{proof}
For $h\le4K_R$ a string starting with $r_*+1$ zeros fails
survival by the crossing time. No crossing can occur earlier.
Extend all strings to the common length $\max(N,r_*+1)$.
The surviving first crossings are disjoint and avoid this cylinder,
so their total mass is at most $1-q$. The loss in the expected
potential is at least
\[
  (2K_R/q)q+(1-2^{-r_*})h-K_R\ge K_R .
\]
For $h>4K_R$ use the bound one for the total crossing mass.
The loss is at least $h/2$. Both estimates give
$\gamma=1-q/8$. The individual bounds follow from
\eqref{eq:drop} and \eqref{eq:hitmoment}.
\end{proof}

\subsection{A shifted weight for the first crossing}

The last part of a string can be much shorter than the whole
string. We need a strict saving after weighting each crossing
by the bridge cost of the remaining time.

\begin{lemma}[A shifted convolution bound]\label{lem:renewal}
There are a fixed integer $M\ge0$ and $\gamma\le\delta<1$ such
that $u_n=a_{M+n}^*$ satisfies
\begin{equation}\label{eq:weighted-kernel}
 \sum_{j=1}^n p_j(h)u_{n-j}\le\delta\Phi(h)u_n
 \qquad(n\ge0,\ h\ge0).
\end{equation}
\end{lemma}
\begin{proof}
Choose $s_0>1$ with $\gamma s_0^3<1$.
If $M+n+1\le s_0^2(M+n-j+1)$, then
$u_{n-j}\le s_0^3 u_n$. Otherwise
$(1-s_0^{-2})(M+n+1)<j$, giving
$a_j^*\le(1-s_0^{-2})^{-3/2}u_n$.
Apply the two estimates in \eqref{eq:contraction}, respectively.
After division by $\Phi(h)u_n$ the left side is at most
\[
 \gamma s_0^3+
 C_R(1-s_0^{-2})^{-3/2}\sum_{k\ge M}a_k^*.
\]
This is at most $\delta=(1+\gamma s_0^3)/2$ for large fixed $M$.
\end{proof}

\subsection{Weak survival on a bridge}

\begin{theorem}[Weak survival]\label{lem:weak}
There is $\kappa>0$ such that for every $h\ge0$, $n\ge0$ and
$y,b\in\R$,
\begin{equation}\label{eq:exact-weak}
 \PP\{\mathcal H_n(h),\ L_n=y,\ \min_{i\le n}L_i\le-b\}
  \ll (1+h)e^{\kappa(y-b)}a_n^*.
\end{equation}
In particular, for $D_1>0$ fixed and $\eta=\kappa/\log3$,
\begin{equation}\label{eq:weak}
 \PP\{\mathcal H_n(h),\ |V_n|\le D_1,\ \min_{i\le n}V_i\le-b\}
 \ll_{D_1}(1+h)e^{-\eta b}a_n^* .
\end{equation}
\end{theorem}
\begin{proof}
Choose $\kappa>0$ small enough that
$\zeta=\delta e^{2\kappa(R+1)}<1$. We prove the bound
$C\Phi(h)e^{\kappa(y-b)}u_n$ in \eqref{eq:exact-weak}
by induction on $n$, simultaneously in $y,b,h$.

On $\{\sigma>n\}$ the event requires $b\le R$ and $y\ge-R$.
The half-open bound in Lemma~\ref{lem:plain} gives a cost of at
most $C_*(R+1)(R+y+2)a_n^*$. Since
\[
 R+y+2\le(2+\kappa^{-1})e^{\kappa(R+y)},\qquad
 a_n^*\le (M+1)^{3/2}u_n ,
\]
this is at most $C_0e^{\kappa(y-b)}u_n$. Here we used $b\le R$ to absorb $e^{\kappa(R+b)}$
in $C_0$. The argument includes $n=0$.

On $\{\sigma=j\}$ put $z=L_j\in(-R-1,-R)$. The suffix starts
with intercept $h(j)$. Its required terminal height and depth,
relative to the cut, are $y-z$ and $b+z$. If the depth had
already been attained before $j$, the new minimum at $j$ attains
it too, so time zero of the suffix is allowed. This explains the
use of arbitrary real $b$. For each fixed prefix the remaining
bits have the original product law. By induction and
\eqref{eq:weighted-kernel}, summing over the first crossing gives
at most
\[
 C e^{\kappa(y-b)+2\kappa(R+1)}
     \sum_{j=1}^n p_j(h)u_{n-j}
 \le C\zeta\Phi(h)e^{\kappa(y-b)}u_n.
\]
Take $C=C_0/(1-\zeta)$ and use $\Phi\ge1$.
Now $u_n\le a_n^*$ and $\Phi(h)\ll1+h$. The possible values
of $L_n$ are spaced by one, so summing over the bounded terminal
window proves \eqref{eq:weak}.
\end{proof}

\begin{corollary}[A minimum before the horizon]\label{cor:deep}
For every horizon $N$ and $b\ge0$,
\[
 \PP\{\exists\, i\in[1,N]:\mathcal H_i(h),\ V_i\le-b\}
     \ll (1+h)e^{-\eta b}.
\]
\end{corollary}
\begin{proof}
Allow time zero and work in $L$ units with depth $b'$.
Induct on $N$ with majorant $\Phi(h)e^{\kappa(R-b')}$.
It is at least one for $b'\le R$. Otherwise the witness must
occur at or after a first crossing $j$. The remaining depth is
$b'+L_j$. Apply the induction hypothesis to the suffix and
\eqref{eq:contraction} to the prefix. The resulting multiplier
is at most $\gamma e^{\kappa(R+1)}<1$. Set $b'=b/\log3$.
\end{proof}

\begin{corollary}[Geometric gaps]\label{cor:weak-gap}
Take $\eta$ from Theorem~\ref{lem:weak} with $a=1/16$. For fixed
$D>0$, $n\ge1$ and $|S-\rho n|\le D$,
\[
 \PP\{S_n=S,\ h_i\ge 1/16\ (1\le i\le n),\
             \min_{i\le n}W_i\le-b\}
   \ll_D e^{-\eta b}n^{-3/2}
\]
in the independent geometric gap law. In particular the mass
of $R_n$ at this duration is $O_D(n^{-3/2})$.
\end{corollary}
\begin{proof}
Use the equality of word masses in Section~\ref{sec:history}.
The noninitial gap endpoint inequalities imply survival at every
positive bit time. The minimum occurs at a gap endpoint and
$|V_S|\le D\log2$. Apply Theorem~\ref{lem:weak} with $h=0$ and
$j=S\ge n$. For the last assertion take $b=0$, including the
initial height, and use Lemma~\ref{lem:prefix}.
\end{proof}

\section{Positive record mass in a fixed band}\label{sec:band}

We prove Theorem~\ref{thm:band} in this section.
We will first produce many words at depth $N=n+L$, for a fixed
$L$, at whose endpoints $H_N-H_n$ is large. A word witnessing
this difference need not itself win. We pass to a winner at one
of the intermediate depths and count how many original words
can give the same prefix of that winner.

\subsection{A discounted occupation estimate}

For a string of duration $S$, write
\[
 \mathcal B(R,b)=\{\min_{j\le S}L_j\ge-R,\ L_S=b\},\qquad
 I_L=\{j:L\le j\le S-L\},\qquad A_L=\sum_{j\ge L}a_j^* .
\]
We use $L$ without a subscript for the fixed number of extra gaps.
For $v>0$ put $Z_L(R,v)=\sum_{j\in I_L}e^{-v(R+L_j)}$.

\begin{lemma}[Discounted visits]\label{lem:visits}
If $R,R+b\ge0$, then
\[
 \EE[\one_{\mathcal B(R,b)} Z_L(R,v)]
   \ll_v (1+R)(2+R+b)A_L a_S^* .
\]
\end{lemma}
\begin{proof}
At each cut $j$, partition according to
$\ell\le R+L_j<\ell+1$. Apply Lemma~\ref{lem:plain} to the
prefix and, conditional on that prefix, to the remaining bits
with initial height $R+L_j$. The contribution is at most
\[
 C_*^2(1+R)(2+R+b)a_j^*a_{S-j}^*
 \sum_{\ell\ge0}(\ell+4)^2e^{-v\ell}.
\]
Splitting $I_L$ at $S/2$ as in \eqref{eq:conv} gives
$\sum_{j\in I_L}a_j^*a_{S-j}^*\le16 A_L a_S^*$.
\end{proof}

Set
\[
 \tau=\log3\left(1-\frac{\log2}{\log(5/2)}\right),\qquad
 Z_L=Z_L(0,\tau).
\]
We have $0<\tau<\log3$ and $(5/2)(1-\pi)<1$.
On $\mathcal B(0,b)$, $M(A)\le G(A)Z_0$ by \eqref{eq:path}.
Here a nonempty nonnegative bridge starts with a one.

\subsection{Controlling all shorter competitors}

Fix $K>0$, $b\ge1$, and a bridge $A\in\mathcal B(0,b)$
of gain $G=G(A)$ and intercept $M(A)\le KG$. At bit time $j$
write $z=L_j$ and $m=S-j$. Consider an inverse history $D'$ to
the same endpoint, of depth $k=P_S-P_j$ and duration $d$, such that
\begin{equation}\label{eq:band-rival}
 f=G(D')\ge G e^{-\tau z},\qquad M(D')\le G/4+f/3.
\end{equation}
We allow any odd realization of the bridge. Denote by $\mathcal D_j$
the event including the bridge and intercept conditions above
that such a pair of histories exists.

\begin{lemma}[Cost of a rival at one cut]\label{lem:band-rival}
Uniformly in $b\ge1$ and $0\le j\le S$,
$\PP(\mathcal D_j)\ll_K b\,a_j^*a_{S-j}^*$.
\end{lemma}
\begin{proof}
The gain identity $f/G=2^{m-d}e^{-z\log3}$ gives
\[
 r=m-d\ge0,\qquad z\log3\le r\log(5/2),\qquad z\le r.
\]
In particular $G\le f\,3^r$. Along $D'$ the terminal height in
units of $\log3$ is $b-z+r\pi\ge-r$. Every one at time $i$ in
$D'$ contributes $f e^{-L_i(D')\log3}/3$ to its intercept.
By \eqref{eq:band-rival} that intercept is at most $f3^r$.
Thus $L_i(D')\ge-r-1$ at the ones. In a string of zeros the
minimum is at the next one or at the terminal time. The same
lower bound therefore holds throughout.

Let $V$ be the last $m$ bits of $A$, $x'$ the input at the cut
and $u$ the start of $D'$. Equality of the outputs gives
\[
 \Delta=2^r u-x',\qquad
 C(V)=2^r C(D')+3^k\Delta .
\]
In particular $\Delta$ is an integer. The affine terms give
$\Delta=T_V-2^r T_{D'}$, where
$T_V\le e^{z\log3}K$ by \eqref{eq:comp} and
$2^r T_{D'}\le e^{z\log3}/4+2^r/3$. Hence
$|\Delta|\le(K+2)(5/2)^r$.
For a fixed prefix, $r,\Delta$ and $D'$ determine $V$ by
Lemma~\ref{lem:code}, since $m$ and $k$ are fixed. We may sum
over all such triples even if a bridge has several witnesses. The product weight of $V$ is exactly
$(1-\pi)^r$ times that of $D'$.

For fixed $r$ the prefix must stay nonnegative and end in $[0,r]$.
Its mass is $O((r+4)^2a_j^*)$. Given the prefix, apply
Lemma~\ref{lem:plain} with initial height $r+1$ and prescribed
terminal height $r+1+b-z+r\pi$ to $D'$. This costs
$O(b(r+4)^2a_d^*)$. Since $a_d^*\le(r+4)^2a_m^*$,
the total cost, including all displacements, is at most
\[
 O_K(b\,a_j^*a_m^*)\sum_{r\ge0}(r+4)^6
                    \big((5/2)(1-\pi)\big)^r .
\]
This argument also covers a cut at a zero bit of the original word.
\end{proof}

Call a bridge \emph{clean} if $Z_0\le K$, $Z_L\le1/4$ and
$\mathcal D_j$ fails for every $j\in I_L$. For
$b=N-\pi S\ge1$ with $|N-(S+1)\pi|\le C$ and
$32C\le\pi(1-\pi)\sqrt{S+1}$, we have
\begin{equation}\label{eq:bridge-lower}
 \PP(\mathcal B(0,b))\ge b\,a_S^*/32 .
\end{equation}
Indeed the mass at count $N$ is at least $1/(32\sqrt{S+1})$
by \cite[Lemma 3.6]{D}, and the fraction of good cyclic starts
is at least $b/S$ by \cite[Lemma 3.9]{D}. By
Lemma~\ref{lem:visits} the loss from $Z_0>K$ is at most
$O(b\,a_S^*/K)$. Choose $K$ so this is at most $b\,a_S^*/128$.
The other losses together are $O_K(b A_L a_S^*)$ by the last
two lemmas. Fix $L\ge1$ large enough that these too cost at most
$b\,a_S^*/128$. Thus clean bridges have mass at least
$b\,a_S^*/64$. Both choices precede the choice of terminal height.

\subsection{From a clean bridge to a record}

Take $N=n+L$ and $S=\lfloor(n-2)/\pi\rfloor$. Now
$2\le n-\pi S\le3$, so $L+2\le b\le L+3$ and
\eqref{eq:bridge-lower} applies for large $n$. Also
$(3/2)^L\le G/6$ since $G=3^b$.

\begin{lemma}[Separation of the two tables]\label{lem:band-gap}
At any odd endpoint $y$ of a clean bridge,
$H_n(y)\le G/4$ and $H_N(y)\ge G/3$.
\end{lemma}
\begin{proof}
For every inverse history $B$ to $y$ of depth $k\le n$ we claim
\[
 M(B)\le (3/2)^L+
   \frac G3\sum_{\substack{j\in I_L\\P_j\ge N-k}}e^{-\tau L_j}
 \le G/4 .
\]
The second bound uses $Z_L\le1/4$. For $k\le L$ the first follows
from $M(B)\le(3/2)^k-1$. For the induction step $k>L$, deleting
the first gap leaves intercept $M(B)-G(B)/3\le G/4$. Choose the
one of $A$ at time $j$ with $P_j=N-k$. Since $N-k\ge L$ and
$S-j\ge k$, this is an interior time. If $G(B)\ge Ge^{-\tau L_j}$,
the history $B$ would satisfy \eqref{eq:band-rival}. Thus the
new summand at $j$, absent from the bound for $k-1$, pays for
the deleted gap. Finally $H_N(y)\ge M(A)\ge G/3$ by the initial
one of $A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:band}]
There is a table increment at some $n<k\le N$ of size at least
$G/(12L)$. Let $B$ be the winning word there, of duration $d$
and gain $f$. Deletion of its first gap bounds the increment by
$f/3$, so $f\ge G/(4L)$. Since $f2^d\le G2^S$, we have
$d\le S+4L$. Write $s=d(B|_n)$ and $r=S+4L-s\ge0$.
Also
$f/G=3^{k-N}2^{S-d}\le 2^{S-s}\le 2^r$.
By Lemma~\ref{lem:prefix}, $B|_n$ is a record with margin at least
\[
 G/(12Lf)\ge u_r,\qquad u_r=(12L\,2^r)^{-1}.
\]

Choose one realization of each clean bridge and one such $k$.
We bound the mass assigned to a given $r$ by counting the
possible data. For each prefix of duration $s$ there are at most
$(r+1)2^r$ choices of the remaining bits and their length.
A full $B$ fixes $y\bmod 3^k$, hence $y\bmod 3^n$.
Using $2^S y\equiv C(A)\pmod{3^N}$ gives $C(A)\bmod 3^n$.
Moreover $0\le C(A)\le K3^N$, so the quotient upon division
by $3^n$ has at most $\lfloor K3^L\rfloor+1$ choices.
These data recover $A$ by Lemma~\ref{lem:code}.
The ratio of the weight of $A$ to that of the prefix is
$\pi^L(1-\pi)^{r-5L}$. Consequently, with
$p_{n,s}(u)=\PP\{S_n=s,R_n(u)\}$ and $q=2(1-\pi)<1$,
\begin{equation}\label{eq:prefix-charge}
 a_S^*/64\le C_{K,L}
     \sum_{r=0}^{S+4L}(r+1)q^r p_{n,S+4L-r}(u_r).
\end{equation}
In \eqref{eq:exact-weak} take $a=1/4$ and choose $\kappa>0$
small enough that $qe^\kappa<1$. This is possible since
decreasing $\kappa$ preserves $\delta e^{2\kappa(R+1)}<1$
in that proof, where $R$ is its fixed crossing level. Using
the initial time for the minimum test gives
\[
 p_{n,s}(u_r)\ll e^{\kappa(n-\pi s)}a_s^*
 \ll e^{\kappa(3+r)}(r+4)^2a_S^* .
\]
Thus the terms $r>R$ on the right of \eqref{eq:prefix-charge}
contribute at most $a_S^*/256$ for a fixed sufficiently large $R$.
Some $r\le R$ gives $p_{n,s}(u_R)\gg a_S^*\gg n^{-3/2}$.
Take $t_0=u_R$ and $D_0=6+R+4L$. The first assertion follows
from \eqref{eq:mass}. The upper bound at every duration in the
band follows from Corollary~\ref{cor:weak-gap}. There are at most
$2D+1$ durations and $2^{-s-1}\asymp_D3^{-n}$ on the band,
which proves both estimates in \eqref{eq:band}.
\end{proof}

\section{Conditional estimates for internal blocks}\label{sec:blocks}

\subsection{The tests and their supporting intervals}

Fix $D>0$, $0<\alpha<1/4$ and $C_0\ge3$. Throughout Sections
5--8 we assume $\len{S-\rho n}\le D$. Recall the
cell \eqref{eq:cell} and the clipped cuts $l_i=\min(b_i,S)$,
with $l_0=0$. The tests have arbitrary endpoint conventions.

We use the same tests on arbitrary binary strings with $n$ ones,
including those starting with zero. A condition on the first letter
will be imposed separately. For each $i$ choose a deterministic
interval $[u_i,u_i+d_i)$ in $[l_{i-1},l_i)$ with $d_i\ge\delta n$
for a fixed $\delta>0$. Write $B_i$ for the bits there. The
\emph{exterior} consists of all remaining bits. We keep the exterior
and the counts $s_i=k(B_i)$ fixed in a group.

\begin{lemma}[The group law]\label{lem:group}
A group with exterior string $z$ and block counts $(s_i)$ has mass
\begin{equation}\label{eq:groupmass}
 \pi^{k(z)}(1-\pi)^{d(z)-k(z)}
 \prod_{i=1}^r p_{d_i}(s_i),\qquad
 p_d(s)=\binom ds\pi^s(1-\pi)^{d-s}.
\end{equation}
In a group of positive mass the blocks are independent uniform
strings of their prescribed counts. The unconditioned mass of
groups with some $s_i\notin[d_i/4,3d_i/4]$ is
$O_{\alpha}(\exp(-\kappa\delta n))$ for an absolute $\kappa>0$.
\end{lemma}
\begin{proof}
A tuple of block strings and an exterior string determines exactly
one input string. Its mass factors over these strings. Summing first
over strings with given counts gives \eqref{eq:groupmass} and the
conditional law by division. The same identity follows by applying
the following equality successively, with all other letters fixed,
\[
 \EE[\one_{\{k(B)=s\}} f(B)]
   = p_d(s)\binom ds^{-1}\!\!\sum_{k(Y)=s} f(Y).
\]
For the last assertion use $3/5<\pi<2/3$, which follows from
$3^3<2^5$ and $2^3<3^2$. A noncentral count has
$|s-d\pi|\ge d/60$. The two binomial tails cost at most
$2\exp(-2d/60^2)$ by the exponential moment bound. Sum over the cuts.
The bound is taken before imposing either $P_S=n$ or a record.
\end{proof}

\subsection{The matching supplied by the one-block theorem}

Here is the precise input from \cite[Corollary 6.10]{B}.
Fix $K,A_0>0$. There are $v,C>0$ such that for all sufficiently
large $d$ and $d/4\le s\le3d/4$, one can choose a matching of
disjoint adjacent pairs among the $d$ letters. A uniform string
$B$ with $s$ ones is observed through the count on each matched
pair and every unmatched letter. Write $t$ for this observation
and $\mathbb P_{d,s}$ for the uniform law just described.
For all integers $0\le h,p\le Kd$ put
\[
       X_{s,h,p}(B)=\Theta_{s+h,d+p}(C(B)).
\]
For these exponents there is a nonnegative $e(t)$ with
$\mathbb E_{d,s} e(t)\le C d^{-A_0}$, such that on each nonempty fibre,
simultaneously for all rotations $\zeta$ and all arcs $I$ of width
$w'\ge2^{-vd}$,
\begin{equation}\label{eq:single}
 \left|\mathbb P_{d,s}\{X_{s,h,p}(B)+\zeta\in I\mid t\}-w'\right|
      \le w'e(t).
\end{equation}
Each observation is weighted by the size of its fibre.
The matching is chosen before the exponents, rotation and arc.
The first bit is free. The leading one in the padding argument of
\cite{B} does not enter $C(B)$ or the length $d$ here.
For $w'<1$ rotate the entire arc into $(0,1)$, preserving its
endpoint conventions. For length one, a missing endpoint can be
rotated to zero and the interval taken to be $(0,1)$. The whole
circle is automatic.

\subsection{What an earlier test can see}

\begin{lemma}[Rotation at a cut]\label{lem:coordinates}
Write a full input as $PBQ$, with $d(P)=u$, $k(P)=a$, $d(B)=d$,
$k(B)=s$, $k(Q)=c'$, $a+s+c'=n$. At a cut $b=u+d+p$ the test
coordinate, even after adding a fixed integer $Z$ to the numerator,
is a translate of $X_{s,a+h',p}(B)$. The translation can depend on
$P,Q$ and their counts. At every cut $b'\le u$ the arrangement of
the letters of $B$ is invisible when $s$ is fixed.
\end{lemma}
\begin{proof}
The numerator is
\[
 Z+3^{s+c'}C(P)+2^u3^{c'}C(B)+2^{u+d}C(Q).
\]
In the third term the factor $2^u$ reduces the binary modulus
to $2^{d+p}$ and $3^{c'}$ cancels in the inverse power of three.
All other terms give an additive rotation on the circle. For
$b'\le u$ the third and fourth terms vanish modulo $2^{b'}$.
These statements also hold for negative $Z$, by reducing it modulo
the largest binary modulus. The coefficient of $C(P)$ explains
the need to keep the later count.
\end{proof}

In a group, the rotation at block $i$ may read the preceding blocks
and the exterior. Every later block starts at or after $b_i$.
Thus the rotation is independent of the arrangement in the later
blocks. Exterior bits between the block and its cut do contribute.

\begin{lemma}[Joint estimate in a group]\label{lem:ordered}
Fix a group with total count $n$ and all block densities in
$[1/4,3/4]$. Use the matchings above with
$K=2C_0/\delta$. Denote expectation within this group by
$\mathbb E_g$. For any real function $|f|\le1$ of the entire tuple
of observations,
\begin{equation}\label{eq:group-law}
 \left|\mathbb E_g[f\one_{\arctest}]-w\mathbb E_g f\right|
 \le w\left(\prod_{i=1}^r(1+C d_i^{-A_0})-1\right).
\end{equation}
The bound holds for $w\ge2^{-cn}$ with $c>0$ sufficiently small.
It allows a fixed exterior translation of the numerator.
\end{lemma}
\begin{proof}
At the $i$th cut both $a+h'_i$ and $p=b_i-u_i-d_i$ are at most
$2C_0 n$. Moreover $w_i\ge w\ge2^{-vd_i}$ for $c\le v\delta$.
Fix the observations $t_1,\ldots,t_r$. By Lemma~\ref{lem:group}
the blocks remain independent under this separate conditioning.
Integrate the last one first. Given all the earlier strings, its
conditional probability lies within $w_r e_r(t_r)$ of $w_r$.
If the relative error for the earlier joint probability is
bounded by $D'$, adjoining this test gives an error at most
$D'+e_r(t_r)(1+D')$. Induction gives the bound
$\prod_i(1+e_i(t_i))-1$. Taking absolute values after conditioning
and using $|f|\le1$ gives
\[
 \left|\mathbb E_g[f\one_{\arctest}]-w\mathbb E_g f\right|
 \le w\,\mathbb E_g\left[\prod_i(1+e_i(t_i))-1\right].
\]
The observations are independent across the blocks. Factoring
the expectation of the product and using the mean error bounds
proves \eqref{eq:group-law}.
\end{proof}

\subsection{Returning to the original word}

Two words belong to the same orbit if they agree on the exterior,
the block counts and all observations. Independent exchanges of
mixed pairs give all words in the orbit.

\begin{theorem}[A common matching for all selections]\label{thm:groups}
For every fixed $A_0>0$ there are $c>0$ and a choice of the
matchings, indexed by block length and count only, with the
following property. Let $\mathcal G_0$ be any union of their orbits
supported on central block counts and $P_S=n$.
For $w\ge 2^{-cn}$ and all sufficiently large $n$,
\begin{equation}\label{eq:raw-law}
 \big|\PP(\mathcal G_0\cap\arctest)-w\PP(\mathcal G_0)\big|
       \ll_{\alpha,\delta,C_0,A_0} w n^{-A_0}.
\end{equation}
The same family works for all such unions, even those defined
after inspecting the orbits.
\end{theorem}
\begin{proof}
In a group use the indicator of $\mathcal G_0$ in
Lemma~\ref{lem:ordered}. Multiply by \eqref{eq:groupmass} and
sum. The masses sum to at most one, $r$ is bounded and every
$d_i\ge\delta n$.

For clarity we give the equivalent induction directly on the
independent bits. It records the two facts needed when the selection
reads several blocks. At an intermediate step use the numerator
$Z+3^{c'}C(P)$ and total exponent $k(P)+c'+h'_i$. Removing a
fixed trailing string $Y$ after $P$ changes the two exterior
parameters to
\[
       c'+k(Y),\qquad Z+2^{d(P)}3^{c'}C(Y).
\]
Integrating over $Y$ therefore costs no error. When the removed
string is the last free block, the second summand is invisible to
all the earlier cuts. At each fixed past and last count the
section of the selection is constant on the observed fibres of
that block. By \eqref{eq:single} its tested mass differs from its
mass times the last width by at most $p_d(s)w_r\varepsilon$,
where $\varepsilon$ bounds the mean error in every block.
This cost is needed only for central past blocks passing all
earlier tests. Their probability, averaged over the last count,
is at most $\prod_{i<r}w_i(1+\varepsilon)^{r-1}$ by induction.
For the main term fix the whole last block. The section on the
past is again invariant, so the induction applies once more.
Writing $E_r$ for the error divided by the volume gives
\[
 E_0=0,\qquad E_r\le E_{r-1}+\varepsilon(1+\varepsilon)^{r-1}.
\]
This yields $(1+\varepsilon)^r-1$. In both proofs, division by
the probability of a record or by the probability of $P_S=n$
is unnecessary.
\end{proof}

If a further deterministic reserve of length proportional to $n$
is required to contain a specified minimum number of ones below
its mean by a fixed multiple of $n$, its failure has exponentially
small unconditioned probability. A finite number of these failures
and the noncentral block counts of Lemma~\ref{lem:group} cost
$O(wn^{-A_0})$ after decreasing $c$. In Section~\ref{sec:proxy}
we use $A_0=8$.

\subsection{A short initial string at a Bellman threshold}

We will also need a small interval estimate for a different
coordinate. It uses the full initial string and holds before any
record selection.

\begin{lemma}[A thin interval at a table value]\label{lem:thin}
Let $0\le k\le S$, $k+m\le n$, and let $I$ be any real interval
of length less than $3^{-k}$. For arbitrary $t\in\R$,
\[
 \PP\{P_S=n,\ \eps_0=1,\ T_A-t-H_m(y)/G(A)\in I\}
 \le \pi^k .
\]
Here $y$ is any odd endpoint realizing the word. The same bound
holds if a further event is imposed inside the braces.
\end{lemma}
\begin{proof}
Write the input as $XY$ with $d(X)=k$ and fix $Y$.
A possible $X$ has $s=n-k(Y)$ ones. In particular $k(Y)\ge m$.
For each realization the affine equation on $Y$ gives
$2^{S-k}y\equiv C(Y)\pmod{3^m}$. Hence $H_m(y)$ is fixed by
periodicity. The total gain is fixed too. Now
\[
 T_{XY}=3^{-s}\big(C(X)+2^kT_Y\big).
\]
Distinct possible prefixes have distinct integer numerators by
Lemma~\ref{lem:code}, and their values of $T_{XY}$ are separated by
at least $3^{-s}\ge3^{-k}$. At most one prefix works. Its original
mass is $\pi^s(1-\pi)^{k-s}\le\pi^k$. Sum over $Y$ under the
unconditioned product law.
\end{proof}

\section{An invariant comparison event}\label{sec:proxy}

Let $\realset$ be the event in the length-$S$ bit space that the
first bit is one, $P_S=n$ and the resulting gap word belongs to $R_n(t)$.
Here $0\le t\le1/3$. We keep the indicators of both bit conditions
in every comparison. Throughout Sections~\ref{sec:proxy}--\ref{sec:align},
estimates involving the prescribed cell are for sufficiently large
$n$ and $w\ge2^{-cn}$, with $c=c(\alpha,C_0)>0$ sufficiently small,
unless a different precision is specified. We may decrease $c$
without changing the matching.

\begin{theorem}[Selection in a prescribed cell]\label{thm:V}
There is $c=c(\alpha,C_0)>0$ such that, for $w\ge 2^{-cn}$ and all sufficiently
large $n$, the invariant event $\comp$ constructed below satisfies
\begin{equation*}\tag{V}\label{eq:V}
 \PP((\realset\dif\comp)\cap\arctest)
        +w\PP(\realset\dif\comp)\ll w\,\rate .
\end{equation*}
The same pairs work for the comparison on the cell and on the
whole space. Moreover
\begin{equation}\label{eq:proxy-law}
 \big|\PP(\comp\cap\arctest)-w\PP(\comp)\big|\ll w n^{-8}.
\end{equation}
The constants are uniform in the margin and the tests.
\end{theorem}

For example, the bits $10101$ encode $(2,2,1)$, a record.
With positions numbered from zero, exchanging the $10$ at $2,3$ gives $10011$,
which fails already at the first gap. Indeed its first intercept is
$1/8$. Thus a conditional estimate on invariant observations requires
a comparison before it can be applied to the record event.

\subsection{The protected parts of the word}

Use the integer scales
\[
 m=\lfloor\alpha n/100\rfloor,\qquad
 J=\lfloor m/10\rfloor,\qquad t_1=\lfloor m/2\rfloor.
\]
Here $t_1$ counts shortcut bits and $m,J$ count gaps. In
Sections~\ref{sec:proxy}--\ref{sec:align} the local parameter $m$
specifies how many gaps to protect. We return to the notation for
future strings in Section~\ref{sec:starts}. Choose
\begin{equation}\label{eq:scales}
 B=K_B\log n,\qquad T_0=K_T\log n,\qquad
 R_0=K_R\log n,\qquad U_0=K_U\log n.
\end{equation}
Choose the four positive constants sufficiently large in this order.

Take a block of length $p=\lfloor\alpha n/4\rfloor$ starting at
$l_{i-1}+\lceil(l_i-l_{i-1})/3\rceil$ for each $i$. For large $n$
it lies in the middle third of $[l_{i-1},l_i)$. The first and last
$p$ bits of the full string lie outside the blocks. Reserve them. Call a
group regular if every block has density of ones in $[1/4,3/4]$,
the first reserve has at least $m+1$ ones, and the last has at least
$m$. The grouped data are the external letters and the count in each
block. By the independent bit law the mass of irregular groups is
$O(e^{-\kappa n})$ for some $\kappa>0$. Use the same reserves if
there are no tests. Use the common family of matchings in
Theorem~\ref{thm:groups} with $A_0=8$. Observe the count on each
matched pair and the value of every unpaired letter. An orbit consists of all words
giving this observation in the group. On a regular orbit with first
bit one and total count $n$, the first and last $m$ gaps are fixed.

For a word in such an orbit let $\underline W_j$ be the
minimum of $W_j$ over its orbit. Each one in increasing order moves
by at most one bit. Hence
\begin{equation}\label{eq:movement}
 0\le W_j-\underline W_j\le\log2,\qquad
 \tfrac14 h_j(A)\le h_j(A')\le4h_j(A)
\end{equation}
for any two words in the orbit. Indeed, in \eqref{eq:path} the
gain at the $j$th gap endpoint and each summand in the normalized
intercept change by factors between $1/2$ and $2$. Write
\[
 T^\partial=\frac13\left(\sum_{0\le j<m}e^{-W_j}
                      +\sum_{n-m\le j<n} e^{-W_j}\right).
\]
The last $m$ gaps and $S$ determine the positions $S_{n-m},\ldots,S_n$.
Both sums are consequently fixed on the orbit. The final sum can
matter even for a long positive excursion since the terminal height
is bounded. The endpoint class modulo $3^m$ is fixed
by the final $m$ gaps by Lemma~\ref{lem:code}.

\begin{definition}[The comparison event]\label{def:proxy}
The event $\comp$ requires a regular group, first bit one,
$P_S=n$, and the following three conditions.
\begin{enumerate}
\item $A|_m$ belongs to $R_m(t)$.
\item $\underline W_j\ge-B$ for $0\le j\le n$ and
$\underline W_j\ge U_0$ for $J\le j\le n-m$.
\item $T^\partial-t-H_m(y)/G(A)>2e^{-T_0}$.
\end{enumerate}
\end{definition}
Every condition is constant on the orbit. In particular, the first
condition refers to the endpoint of the prefix, while the third uses
the endpoint of the entire word. Theorem~\ref{thm:groups} now gives
\eqref{eq:proxy-law}. Under the second condition,
\begin{equation}\label{eq:trunc}
 0\le T_A-T^\partial\le n e^{-U_0}/3=o(e^{-T_0}).
\end{equation}

\subsection{True records excluded by the comparison}

\begin{lemma}[Missed records]\label{lem:miss}
Under the hypotheses of Theorem~\ref{thm:V} one has
\[
 \PP((\realset\setminus\comp)\cap\arctest)
     +w\PP(\realset\setminus\comp)\ll w\,\rate.
\]
\end{lemma}
\begin{proof}
An irregular group costs $O(wn^{-8})$ after decreasing $c$.
On regular groups take the union of the orbits meeting each missed
event. Each such union is invariant, so Theorem~\ref{thm:groups}
bounds its tested mass by $w$ times its mass plus $O(wn^{-8})$.
We estimate the enlarged events without any test. All words in the
union have $h_j\ge1/16$ at each positive gap endpoint by
Lemma~\ref{lem:prefix} and \eqref{eq:movement}.

At any fixed bit time only a pair straddling the cut can affect
the cumulative count. Hence $L_i$ changes by at most one throughout
an orbit. Charge first all orbits containing a word with some
$V_i<-B$. Every member then has a minimum below $-B+\log3$.
The intercept is smallest within each gap at its right endpoint,
among the positive times after reading the initial one of that gap.
Theorem~\ref{lem:weak} thus gives $O_D(e^{-\eta B}a_S^*)$ for this
charge, at most $O(n^{-3})$ for large $K_B$.

If the middle barrier fails on any remaining orbit, its witnessing
gap endpoint is at a bit time $i$ with $J\le i\le S-m$.
All members satisfy $L_i\le U_0/\log3+1$ at that same time.
Put $R=B/\log3$, $W=U_0/\log3+1$ and $y=n-S\pi$.
For each $0\le z=R+L_i\le R+W$, the prefix has mass at most
$C_*(R+1)(z+2)a_i^*$ by Lemma~\ref{lem:plain}.
The suffix starts at translated height $z$ and ends at $R+y$.
Its admissible mass is at most $C_*(z+1)(R+y+2)a_{S-i}^*$
if $R+y\ge0$, and zero otherwise. The prefix and suffix use
disjoint bits. There are at most $R+W+1$ possible values of $z$.
Since $|y|$ is bounded and $J,m$ are proportional to $n$, the
total is bounded by
\begin{equation}\label{eq:middle}
 C_D(1+B)^2(1+B+U_0)^3 (S+1)a_J^*a_m^*
       \ll_{D,\alpha}\rate .
\end{equation}

Condition 1 holds for every true record. If only condition 3 fails,
then $M(A)\ge tG(A)+H_m(y)$ for the true record. In view of
\eqref{eq:trunc}, on its entire orbit we have
\[
      -e^{-T_0}\le T_A-t-H_m(y)/G(A)\le 3e^{-T_0}.
\]
Apply Lemma~\ref{lem:thin} with $k=\lfloor T_0/(2\log3)\rfloor$.
For large $n$ we have $k+m\le n$ and $4e^{-T_0}<3^{-k}$.
The mass of the enlarged event is at most $\pi^k=O(n^{-3})$
on choosing $K_T$ sufficiently large. We impose no record
condition when estimating this interval probability.
In particular, the tested mass plus $w$ times the untested mass
of the missed records is
\[
 \ll_{D,\alpha,C_0} e^{-c_1 n}
  +w\left(n^{-8}+e^{-\eta B}a_S^*+\pi^k+
   (1+B)^2(1+B+U_0)^3(S+1)a_J^*a_m^*\right)
\]
for some $c_1>0$. Decreasing $c$ absorbs the first term and
proves the assertion.
\end{proof}

\subsection{A suffix of a shortest veto}

\begin{lemma}[A suffix with sufficient gain]\label{lem:veto}
For $A\in\comp\setminus\realset$ fix any odd realization and
choose a shortest veto $D'$ at its endpoint.
It has a suffix $D_1$ of length $k=n-\ell>m$ such that
\begin{equation}\label{eq:found}
 \frac{G(D_1)}{G(A)}\ge \beta_\ell=\frac{e^{-T_0}}{(1+\ell)^2},
 \qquad M(D_1)\le M(A)+G(D_1)/3.
\end{equation}
\end{lemma}
\begin{proof}
By condition 3, every history of length at most $m$ has intercept
less than $M(A)-tG(A)-2e^{-T_0}G(A)$. Thus $\len{D'}>m$.
From its final $m$ gaps to the full veto the intercept increases by
more than $2e^{-T_0}G(A)$, also in the equal-depth case of
\eqref{eq:veto}. Prepending one gap increases the intercept by
one third of the gain of the new suffix. Write $H=e^{-T_0}G(A)$.
If all suffixes of length $k>m$ had gain less than
$H/(1+n-k)^2$, each increment, with $d=1+n-k$, would be
less than $H/(3d^2)\le H/d-H/(d+1)$. The sum would be at
most $H$. Thus at least one suffix has the first property.
Removing its first gap leaves a proper suffix of $D'$ which cannot
veto $A$ by minimality. This gives the second property.
\end{proof}
We retain $D'$ for a later cancellation argument. The suffix $D_1$
need not itself veto the candidate.

\section{Replacing histories of equal depth}\label{sec:depth}

We bound $\comp\setminus\realset$ in two steps. The first
replacement compares words with the same number of gaps. The second
compares strings of the same duration. These yield different
likelihood ratios, both needed below.

\subsection{The signed displacement}

Fix a witness as in Lemma~\ref{lem:veto}. Write $A=PV$ with
$\len P=\ell$, $\len V=\len{D_1}=k$. Use the realization $X$
fixed when choosing the veto, put $x'=U^\ell X$, and let $z$
start the path $D_1$ to the same $y$.
Put
\[
 r_0=d(V)-d(D_1),\qquad
 \Delta=T_V-2^{r_0}T_{D_1}.
\]
We use $r_0$ for a signed time difference and $r$ for the number of
tests. As the next identity shows, $\Delta$ is a dyadic rational
and need not be integral when $r_0<0$. For $P$ empty take
$S_\ell=W_\ell=0$.

\begin{lemma}[The first displacement]\label{lem:offset}
One has
\begin{align}
 G(D_1)/G(A)&=2^{r_0}e^{-W_\ell}, &
 \Delta&=2^{r_0}z-x', \label{eq:delta}\\
 C(A)&=3^kC(P)+2^{S_\ell}\big(2^{r_0}C(D_1)+3^k\Delta\big),
      \label{eq:first-image}\\
 \len\Delta&\le 2^{r_0}\left(n e^B/(3\beta_\ell)+1/3\right).
      \label{eq:delta-size}
\end{align}
For fixed $P,D_1,r_0,\Delta$ there is at most one $A$.
\end{lemma}

\begin{proof}
The two gains of the tails have ratio $2^{r_0}$. Equate their
outputs and use \eqref{eq:conc} to get the first two lines.
The global barrier gives $T_A\le n e^B/3$. In fact, each of the
$n$ odd steps contributes at most $e^B/3$ to $T_A$. Both $T_V$
and $2^{r_0}T_{D_1}$ are nonnegative. By \eqref{eq:found},
\[
 T_V\le e^{W_\ell}T_A,\qquad
 2^{r_0}T_{D_1}\le e^{W_\ell}T_A+2^{r_0}/3,\qquad
 e^{W_\ell}\le 2^{r_0}/\beta_\ell .
\]
The absolute difference is bounded by the larger term. The data determine $d(V)$ and $C(V)$,
hence $V$ by Lemma~\ref{lem:code}.
\end{proof}

\subsection{A large shortening pays for its displacement}

\begin{proposition}[Large shortening]\label{prop:long}
Under the hypotheses of Theorem~\ref{thm:V}, for sufficiently large
$K_R$, the mass of candidates in
$\comp\setminus\realset$ with a witness satisfying $r_0\ge R_0$
and passing $\arctest$ is $O(wn^{-3})$. Omitting $\arctest$ gives
$O(n^{-3})$.
\end{proposition}
\begin{proof}
Put
\[
 L_0=\lceil R_0\rceil,\qquad
 D_*=\left\lceil\frac{S e^{B+T_0}(1+n)^2}{3}+\frac13\right\rceil,
 \qquad \chi=2(1-\pi)=2^{1-p_*}<1 .
\]
Suppose that $f\ge0$ is an integer with $L_0+f\le\alpha n/4$
and $\chi^f\le w$. We claim the tested mass is at most
\begin{equation}\label{eq:long-cost}
 3^r w\,\mathcal L,\qquad
 \mathcal L=(S+1)^2(n+1)(2D_*+1)\chi^{L_0}.
\end{equation}
For $r_0\ge L_0$, $\Delta$ is integral. By \eqref{eq:delta-size},
$n\le S$ and $\beta_\ell^{-1}\le e^{T_0}(1+n)^2$, its absolute
value is at most $2^{r_0}D_*$. The exact ratio is
\begin{equation}\label{eq:first-ratio}
 \frac{\PP(V)}{\PP(D_1)}
       =(1-\pi)^{r_0}=2^{-p_*r_0}.
\end{equation}
Fix $S_\ell,k,r_0,\Delta$. Each pair $P,D_1$ has at most one
preimage by Lemma~\ref{lem:offset}. Enlarge the image to independent
bit strings of the given durations and counts, retaining only the
tests in \eqref{eq:first-image}. In particular we can drop both
first-letter conditions.

Suppose first $r_0\le\alpha n/4$. Place $r_0$ zeros between $P$
and $D_1$. These zeros specify positions in the numerator and carry
no sampling weight. Put $z_0=S_\ell+r_0$. Let $j$ be the largest
index with $l_j\le z_0+\alpha n/4$, taking $j=0$ if there is no
such positive index. Split $D_1=Q_0Q_1$ in bits, with $Q_1$ starting
at $u=\max(z_0,l_j)$. The early cuts $1,\ldots,j$, clipped again
at $S_\ell$, have successive gaps at least $\alpha n/2$.
Indeed the extra clipping removes at most $r_0+\alpha n/4$ from
the last gap. For the late cuts the first gap from $u$ is at least
$\alpha n/4$, by the threshold if $u=z_0$ and by separation otherwise.
Every early $b_i$ is at most $u$ unless $Q_1$ is empty.
In that exceptional case its numerator is zero.

Fix $Q_0$. The required count $t=k-k(Q_0)$ of $Q_1$ is now known.
Discard infeasible counts. The old numerator becomes
\[
 3^k C(P)+2^u C(Q_1)+W,\qquad
 W=2^{S_\ell}3^k\Delta+2^{z_0}3^t C(Q_0).
\]
For each $P$, apply Lemma~\ref{lem:peel} below to $Q_1$ with
preceding count $\ell+k(Q_0)$. This costs at most
$3^{r-j}\prod_{i>j}w_i$. Early tests are independent of $Q_1$
at the prescribed count, since $2^u C(Q_1)$ vanishes modulo
their moduli. Apply the same lemma to $P$ with later count $k$
and exterior $W$, at cost $3^j\prod_{i\le j}w_i$. These estimates
include the prescribed counts. Averaging over $Q_0$ gives $3^r w$.

Summing \eqref{eq:first-ratio} over at most $2^{r_0}(2D_*+1)$
displacements now costs at most $(2D_*+1)\chi^{r_0}$ times
the image bound. If $r_0>\alpha n/4$, discard all tests on the image
and use $\chi^{r_0}\le\chi^{L_0}\chi^f\le\chi^{L_0}w$.
A union over $S_\ell,r_0,k$ proves \eqref{eq:long-cost}.
With no tests the same calculation gives $\mathcal L$.

Take $f=\lfloor\alpha n/8\rfloor$ and decrease $c$ so that
$c<(p_*-1)\alpha/8$. Both conditions on $f$ then hold for large
$n$. Since $S=O(n)$, it suffices to choose
$K_R(p_*-1)\log2>9+K_B+K_T$.
\end{proof}

\begin{corollary}[An early cut]\label{cor:short}
Choose $K_U>K_R\log2+K_T+4$. For every remaining witness,
\[
      \ell<J,\qquad \len{r_0}=O(\log n),\qquad
      S_\ell\le \rho\ell+B/\log2 .
\]
\end{corollary}
\begin{proof}
The gain inequality gives
$r_0\log2\ge W_\ell-T_0-2\log(1+\ell)$.
Use $W_\ell\ge-B$ for the lower bound on $r_0$. Since $k>m$,
any $\ell\ge J$ would satisfy $W_\ell\ge U_0$ and force
$r_0>R_0$. The final inequality follows from $W_\ell\ge-B$.
\end{proof}

Although the time difference is now logarithmic, the discarded
prefix can still have length proportional to $n$. The next step
will avoid enumerating that prefix.

\section{Aligning the two paths}\label{sec:align}

\subsection{A local initial state}

For the remaining witnesses of Corollary~\ref{cor:short} define
\[
 d=1+(r_0)_+,\quad e=1+(-r_0)_+,\quad u=S_\ell+r_0,\quad
 s=S_\ell+d=u+e .
\]
The two paths start at $x'$ and $z$ in \eqref{eq:delta}. We read
$d$ and $e$ bits, respectively, starting at the two tails. Both fixed initial ones are then in the past.
These pieces exist since $k=n-\ell$ and $d+e=O(\log n)$.
We have $s\le\rho J+O(\log n)$ and $t_1-s\gg_\alpha n$.
Write $X_\tau=T^\tau X$ and $Z_\tau=T^{\tau-u}z$ for $s\le\tau\le S$.
Thus $X_S=Z_S=y$ even when $u$ is negative.

\begin{lemma}[A polynomial list of initial states]\label{lem:initial}
Let $i,j$ count the ones in the two pieces of length $d,e$, with
numerators $C_x,C_z$. The tuple $(s,i,j,B_s)$ with
$B_s=3^i Z_s-3^j X_s$ belongs to a deterministic set of at most
$n^{O(1)}$ integer tuples.
\end{lemma}
\begin{proof}
Put $E_0=2^d z-2^e x'=2^e\Delta$. The affine identities give
\begin{equation}\label{eq:aligned}
 2^{d+e}B_s=3^{i+j}E_0+3^i2^d C_z-3^j2^e C_x.
\end{equation}
The numerator of any string of length $d$ is at most $3^d-2^d$,
by induction on the last bit. Hence
$\len{B_s}\le3^{d+e}(\len{E_0}+2)$. By \eqref{eq:delta-size}
and Corollary~\ref{cor:short}, $\len{E_0}\le n^{O(1)}$.
For example, for integer bounds $d+e\le J_*$ and $|E_0|\le R_*$,
take the whole box with at most
\[
 (t_1+1)(J_*+1)^2\big(2\cdot3^{J_*}(R_*+2)+1\big)
\]
entries. We can choose $J_*=O(\log n)$ and $R_*=n^{O(1)}$.
With $L_0,D_*$ as in
Section~\ref{sec:depth}, choose the least integer $E_*$ such that
\[
 2^{E_*}\ge 2^{L_0}e^{B+T_0}(1+n)^2,
 \qquad J_*=L_0+E_*,\qquad R_*=2^{L_0}D_* .
\]
Indeed $d\le L_0$ and $2^e=2^{d-r_0}\le 2^{E_*}$ by
\eqref{eq:found} and $W_\ell\ge-B$. Also
$|E_0|\le 2^dD_*$. In this enumeration the discarded prefix enters only through
its duration. In particular we never enumerate its possible strings.
\end{proof}

\subsection{A predictable process}

Weaver~\cite[Section 6 and Appendix A]{saved} uses predictability
on the two aligned paths to study earlier arrivals from smaller
starts. In particular, few disagreements leave a long common block,
with different consequences for equal and unequal counts of ones.
Here we use the unrestricted law on the first string alone. Many
disagreements will give a surplus of ones in the remaining part
of the other string. We will use this surplus while imposing
the digit tests on the original word.

Fix a tuple in this set. Under the reference law the first path uses independent
$\Ber(\pi)$ bits from time $s$. No validity or coalescence
condition is imposed in defining the update. Set $v_s=j-i$ and $\beta_s=B_s/3^i$.
Use the ring $\Z[1/3]$ for the offsets. At each time $\tau$, the
second bit $\eps'$ equals the first bit $\eps$ if $\beta_\tau$
is even in this ring, and equals $1-\eps$ otherwise. Update by
\begin{equation}\label{eq:predict}
 v'=v+\eps'-\eps,\qquad
 2\beta'=3^{\eps'}\beta+\eps'-3^{v'}\eps .
\end{equation}
The right side reduces to zero modulo two. Thus the recurrence is
defined on the whole independent bit space. In particular the
decision to count a mismatch precedes the reading of $\eps$.

For actual paths this gives $Z_\tau=3^{v_\tau}X_\tau+\beta_\tau$.
Equivalently, increment $i,j$ by $\eps,\eps'$ at each step and store
$B=3^iZ_\tau-3^jX_\tau$. Its update is
\[
 2B'=3^{\eps+\eps'}B+3^{i+\eps}\eps'-3^{j+\eps'}\eps .
\]
The integer form gives the same parity decision without dividing by
powers of three. With $a(\tau)$ and $a'(\tau-u)$ the cumulative
counts from $X$ and $z$, respectively,
\begin{equation}\label{eq:countshift}
 v_\tau=\ell+a'(\tau-u)-a(\tau).
\end{equation}

\begin{lemma}[Cancellation]\label{lem:absorb}
For any actual witness for $A\in\comp\setminus\realset$,
$X_\tau\ne Z_\tau$ at every aligned time $s\le\tau\le S_m$.
This includes even states and in particular excludes
$(v,\beta)=(0,0)$ by time $t_1$.
\end{lemma}
\begin{proof}
Suppose the two states agree. Their remaining durations agree, so
determinism carries the equality forward to time $S_m$. At this
time the common state is odd. The suffix from there to $y$
contains exactly $n-m$ odd steps and has the same gap word on
both paths. In particular, the suffix lies entirely inside $D_1$.

Write $D'=D_0'D_1$ for the \emph{full} veto. The head $D_0'$ must
be restored before we cancel the common suffix. The path obtained
by concatenation is the path of $D'$ itself. Indeed the starting
integer is the same, and two odd stopping times of a given orbit
with the same number of preceding odd steps coincide. Otherwise
the earlier odd time would contribute another odd step. This
argument identifies the intercept even when a path is initially
specified only by its starting value, depth and endpoint.

Cancellation leaves a history to the endpoint of $A|_m$ of depth
$\len{D'}-(n-m)$, between zero and $m$. The remaining history
is shorter than $A|_m$ precisely when $D'$ was shorter than $A$.
The common suffix has positive gain. Removing it divides the
intercept difference and the reference gain by this same number.
Thus both the strict and weak comparisons in \eqref{eq:veto}
retain their respective signs. This contradicts condition 1
of Definition~\ref{def:proxy}.
\end{proof}

\begin{lemma}[Drift before the first test]\label{lem:drift}
There are constants $c_2,c_3>0$ and an event $\mathcal A$
depending only on the first $t_1$ bits such that
\[
 \PP(\mathcal A)\le 3\exp(-c_3n^{1/3}),\qquad
 v_{t_1}\le -c_2 n^{1/3}\quad\text{outside }\mathcal A
\]
for every remaining actual witness. The same prefix event works
for all durations in the prescribed window and all margins.
\end{lemma}
\begin{proof}
Put $h=n^{1/3}$, $\delta_*=\alpha/5000$, and $\sigma=\delta_*/100$.
Use
\[
   q=\lceil h\rceil,\qquad a_*=\sigma/h,\qquad
   b=\lceil20\sigma h^2\rceil .
\]
We take one candidate box for all $S$, using $3n$ in place of $S$
in the bound defining $D_*$. Thus $J_*=O(\log n)$ and
$N_0$, the size of the box, is polynomially bounded. Every actual
start satisfies $s\le2J+O(\log n)$ and $s+qb\le t_1$ since
$qb\le\delta_* n$ and $t_1-2J\ge 2\delta_* n$ for large $n$.
Discard the event
\[
 \max_{\tau\le t_1}|P_\tau-\pi\tau|>4a_* t_1 .
\]
By the exponential moment bound for independent bits and a union
over times, its probability is at most
$2(t_1+1)\exp(-2a_*^2 t_1)$. On the remaining paths
$V_\tau\le4a_*t_1\log3$ up to time $t_1$.

Fix one candidate tuple and let $N$ count the mismatches in
$[s,t_1)$. If $N<q$, at least one of the first $q$ disjoint
$b$-bit intervals is free of mismatches. At its beginning $\tau$
we have $|v_\tau|\le J_*+q$, since each mismatch changes $v$
by one. During this interval $v$ is constant.

Suppose $v_\tau=0$. The two remaining strings have the same
duration and, by \eqref{eq:countshift}, the same number of ones.
Write $g$ for their common gain. Their intercepts are nonnegative
and bounded above by $M(A)$ and $M(D_1)$, respectively, since
omitting an initial part removes a nonnegative contribution.
Thus $gX_\tau$ and $gZ_\tau$ both lie in
$[y-\max(M(A),M(D_1)),y]$. Using $G(A)=e^{V_\tau}g$,
\eqref{eq:found} and \eqref{eq:delta} gives
\begin{equation}\label{eq:beta-growth}
 |Z_\tau-X_\tau|
 \le e^{V_\tau}\left(\frac{S e^B}{3}+\frac{2^{L_0}e^B}{3}\right)
 < 2^b .
\end{equation}
Indeed $t_1\le n$ gives a logarithmic upper bound
$4\sigma h^2\log3+O(\log n)$ for the middle expression,
whereas $b\log2\ge20\sigma h^2\log2$. The common $b$ bits
force $2^b\mid Z_\tau-X_\tau$ by Lemma~\ref{lem:code}. Equality
of the states now contradicts Lemma~\ref{lem:absorb}. This use of
the common endpoint needs no estimate on the intervening offsets.

For $v\ne0$, fix the past up to $\tau$ before examining the run.
An actual witness requires
\[
          (3^v-1)X_\tau+\beta_\tau\equiv0\pmod{2^b}.
\]
All powers of three in the denominator are units. Multiplication
by $3^{\max(-v,0)}$ makes the coefficient of $X_\tau$ a nonzero
integer of absolute value $c_v=3^{|v|}-1$. For any two
solutions their difference times $c_v$ vanishes modulo $2^b$.
For $0\le x<2^b$ among these solutions the values
$\lfloor c_v x/2^b\rfloor$ are distinct, so at most $c_v$ input
classes are possible. Each class imposes one $b$-bit string by
Lemma~\ref{lem:code},
of probability at most $\pi^b$. In forming the exceptional event use
only pasts with $0<|v_\tau|\le J_*+q$ and the listed permissible
$b$-bit strings. There is no conditioning on the ultimate value of
$N$. A union over starts costs at most
$(t_1+1)3^{J_*+q}\pi^b$ per tuple.

For the other case put $\gamma=(2\pi-1)/4$ and
$\xi=(1-\pi)e^\gamma+\pi e^{-\gamma}<1$. Indeed,
$e^x\le1+x+2x^2$ for $|x|\le1/2$ gives $\xi\le1-2\gamma^2$.
At a mismatch the increment in $v$ is $1$ on a zero and $-1$
on a one. The one-step conditional mean gives
\begin{equation}\label{eq:drift}
 \EE\left[e^{\gamma(v_{t_1}-v_s)}\xi^{-N}\right]=1,\qquad
 \PP\{N\ge q,\ v_{t_1}-v_s\ge-L\}\le e^{\gamma L}\xi^q .
\end{equation}
Take the union over all $N_0$ tuples. If we require
$q_0$ extra ones on the remaining path, the large-mismatch exception
for each tuple costs at most $e^{\gamma(q_0+J_*)}\xi^q$ by
\eqref{eq:drift}, since $|v_s|\le J_*$. Thus the full prefix exception for a target
$q_0$ has the finite upper bound
\begin{align}
 \PP(\mathcal A)&\le \mathcal H+
       N_0 e^{\gamma(q_0+J_*)}\xi^q,\label{eq:prefix-cost}\\
 \mathcal H&=2(t_1+1)e^{-2a_*^2 t_1}
       +N_0(t_1+1)3^{J_*+q}\pi^b .\notag
\end{align}
To finish, set
\[
 d_*=-\tfrac14\log\xi,\qquad c_2=d_*/\gamma,\qquad
 c_3=\min(d_*,\sigma^2\delta_*),\qquad q_0=\lceil c_2h\rceil .
\]
The three terms above are each at most $e^{-c_3 h}$ for large $n$.
For the height alarm use $t_1\ge\delta_* n$ to bound its logarithm
by $-2\sigma^2\delta_*h+O(\log n)$. For a run off the diagonal
the logarithm is at most $20\sigma h^2\log\pi+O(h+\log n)$.
For the drift exception it is at most $-3d_* h+O(\log n)$.
Every start and every tuple was included before testing for a
witness, which gives the asserted uniformity.
\end{proof}

\subsection{A terminal segment estimate with all earlier cuts retained}

We give a separate upper bound on the replacement space. This
makes explicit how the factor $w$ survives the change in the number
of ones. The argument uses only the unweighted consequence of
\cite[Corollary 6.10]{B}. There are no pairs to transport from the
original word.

\begin{lemma}[Successive removal of terminal segments]\label{lem:peel}
Suppose $u$ bits have already been read and $u+L\le S$.
For this lemma clip the cuts at the end of the current string,
so $\tilde l_i=\min(b_i,u+L)$ and $\tilde l_0=u$. Require
$\tilde l_i-\tilde l_{i-1}\ge\delta n$ for every $1\le i\le r$,
where $\delta>0$ is fixed. Let $Y$ be a string of $L$ independent
$\Ber(\pi)$ bits. For integers $0\le a\le u$, $c'\ge0$, $k\ge0$
and \emph{any} integer $D'$, we have
\begin{equation}\label{eq:peel}
 \PP\left\{\begin{array}{l}
 k(Y)=k,\quad
 \Theta_{a+k+c'+h'_i,b_i}
         (D'+2^u3^{c'}C(Y))\in I_i\\
 \text{for every }1\le i\le r
 \end{array}\right\}\le 3^r w .
\end{equation}
This holds for $w\ge2^{-cn}$ and all sufficiently large $n$, with
$c>0$ depending only on $\delta,C_0$. There is no
lower bound on the probability of $k(Y)=k$.
\end{lemma}

\begin{proof}
We can enclose the arcs in closed arcs of the same widths, using
the whole circle for width one. Reduce $D'$ modulo the largest
binary modulus, once for all the cuts. For an empty list use the
bound one. If $b_r<u+L$, first fix the entire string $Z$ after
$b_r$. Put $s=k(Z)$. If $s>k$ the event is empty. Otherwise its
tests on the part up to $b_r$ have target count $k-s$ and later
count $c'+s$. Indeed the contribution of $Z$ itself is a multiple
of $2^{b_r}$, and all earlier summands acquire the factor $3^s$.
The resulting bound is uniform in $Z$, so averaging costs nothing.

We can therefore work with the string ending at $u+L$ and last
cut satisfying $b_r=u+L+p$, $p\ge0$.
Take $u+m'=b_{r-1}$ if $r>1$ and $m'=0$ otherwise, write
$Y=PQ$ with $d(P)=m'$, $d(Q)=d=L-m'$, and fix $s=k(Q)$.
The numerator splits as
\begin{equation}\label{eq:peel-split}
  D'+2^u3^{s+c'}C(P)+2^{u+m'}3^{c'}C(Q).
\end{equation}
All earlier cuts see the first two terms only. They test $P$ with
target count $k-s$ and later count $s+c'$. The induction works
for arbitrary later count, since it cancels from the local
exponent. We omit $s>k$.

For a fixed $P$ with $k(P)=k-s$, the last coordinate is a translate of
\[
 2^{-d-p}[-3^{-(s+a+k(P)+h'_r)}C(Q)]_{2^{d+p}} .
\]
Indeed $2^{u+m'}$ cancels in the binary modulus and $3^{c'}$
cancels in the ternary power. This identity is exact at a boundary.
If $d/4\le s\le 3d/4$, the uniform fixed-count estimate in
\cite[Corollary 6.10]{B} gives conditional probability at most
$2w_r$, with a free first letter. Its hypotheses follow from
$d\ge\delta n$, $p\le C_0 n$, $a+k(P)+h'_r\le S+C_0n$ and
$w_r\ge w\ge2^{-cn}$. Denote $\PP(k(Q)=s)$ by $p_d(s)$.
For this $P$ the probability including the count is at most
\[
        f_d(s)=2w_r p_d(s)+
          \one_{\{s<d/4\ {\rm or}\ s>3d/4\}}p_d(s).
\]
The same bound applies to a noncentral count by discarding the last
test. By the binomial tail estimate,
$\sum_s f_d(s)\le2w_r+2\exp(-2d/60^2)\le3w_r$.
Integrating over $P$ for each $s$ uses the inductive estimate
$3^{r-1}\prod_{i<r}w_i$. Multiplication and summation give
\eqref{eq:peel}. The factor $p_d(s)$ was retained until this last sum.
\end{proof}

\begin{lemma}[An exterior depending on the count]\label{lem:flexible}
In Lemma~\ref{lem:peel} omit the condition $k(Y)=k$, put
$k=k(Y)$ in all the coordinates and allow $c'=c'(k)$ and
$D'=D'(k)$ to be arbitrary functions of this count. The same
bound $3^r w$ holds.
\end{lemma}
\begin{proof}
We use the same induction, summing only over the final count $s=k(Q)$ at each step. For fixed $P,s$ the two parameters are known. On the earlier
cuts, for $j=k(P)$ the new functions are
\[
       c''(j)=s+c'(j+s),\qquad D''(j)=D'(j+s).
\]
These are also the functions obtained when fixing a surplus
string of count $s$ after the last cut. Thus the earlier problem is
of the same form with no condition on $j$. Its bound multiplies $f_d(s)$, and the sum over $s$ again
costs at most $3w_r$.
\end{proof}

\subsection{The equal-time replacement}

Put $\tau=t_1$, $L=S-\tau$, and write $A$ in bits as $PQ$ with
$d(P)=\tau$. We now use $a=k(P)$, $k=n-a$. Fix the past $P$ and
one of the candidate tuples. Read its update to time $\tau$.
Outside the exceptional event of Lemma~\ref{lem:drift}, a remaining
actual witness has $g=-v_\tau\ge c_2 n^{1/3}$.
By \eqref{eq:countshift},
\[
       a-g=\ell+a'(\tau-u)\ge0 .
\]
The remaining competitor string $Q'$ has length $L$, with $k+g$
ones. Its first letter can be zero. At the common endpoint,
\[
 3^k X_\tau+C(Q)=3^{k+g}Z_\tau+C(Q').
\]
Consequently
\begin{equation}\label{eq:second-image}
 C(Q)=C(Q')+H,\quad H=3^{k+g}\beta_\tau,\qquad
 C(A)=3^k C(P)+2^\tau(H+C(Q')).
\end{equation}
Here $H$ is determined by the past and the tuple. If $H$ is not
integral there is no actual witness. Equivalently, for the integer
state $(i,j,B_\tau)$ with $i-j=g$, we may compute the displacement
as $\lfloor3^{k+g}B_\tau/3^i\rfloor$. On every actual pair the
division is exact.

\begin{proposition}[A replacement of equal duration]\label{prop:second}
Use the tests and precision of Theorem~\ref{thm:V}.
Fix a nonnegative integer $q_0$, an event $\mathcal A$ on the
first $\tau$ bits and $N_0$ candidates. For each candidate let
$g\in\N$ and $H\in\Z$ be arbitrary functions of these bits.
Count strings $PQ$ passing \eqref{eq:cell} with $P_S=n$ for which
$P\in\mathcal A$ or some candidate has $q_0\le g\le a$ and admits
a string $Q'$ of length $L$ with
\[
     k(Q')=k+g,\qquad C(Q)=C(Q')+H .
\]
Their total mass is at most
\begin{equation}\label{eq:budget}
        3^r w\left(\PP(\mathcal A)+
                   N_0\left(\frac{1-\pi}{\pi}\right)^{q_0}\right).
\end{equation}
\end{proposition}
\begin{proof}
For an exceptional past use Lemma~\ref{lem:peel} on the old tail,
with $u=\tau$, $a=k(P)$, $c'=0$ and exterior $3^kC(P)$.
For a fixed past and candidate with feasible counts, the prescribed
displacement and Lemma~\ref{lem:code} show that each $Q'$ determines at most one
$Q$. This remains true if a given $Q$ has several witnesses.
The likelihood ratio is
\begin{equation}\label{eq:second-ratio}
 \frac{\PP(Q)}{\PP(Q')}=
 \frac{\pi^k(1-\pi)^{L-k}}{\pi^{k+g}(1-\pi)^{L-k-g}}
       =\left(\frac{1-\pi}{\pi}\right)^g .
\end{equation}
No stopping bit is charged in either string. In particular $H$ is
fixed before any of the new tail bits are averaged. After using this
multiplicity and ratio, enlarge the image to \emph{all} strings
$Q'$ with $k+g$ ones satisfying the transformed tests.
Apply Lemma~\ref{lem:peel} with the following data.
\[
 u=\tau,\qquad a_{\rm new}=a-g,\qquad k_{\rm new}=k+g,\qquad
 c'=0,\qquad D'=3^kC(P)+2^\tau H .
\]
The total exponent $a_{\rm new}+k_{\rm new}+h'_i=n+h'_i$ is
unchanged for every cut. The first available gap is at least
$\alpha n-\tau\ge\alpha n/2$ and every later gap is unchanged.
Thus the new space costs $3^r w$ uniformly in the signed displacement.
Sum first against the original probability of the past, then over
the $N_0$ candidates. Since $\pi>1/2$, this proves \eqref{eq:budget}.
\end{proof}

\subsection{Completion of the selection estimate}

The two replacements use different samples. In the table the ratio
is the mass of the old string divided by that of its image.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
 & Section~\ref{sec:depth} & Section~\ref{sec:align}\\
\midrule
Strings & $V\longmapsto D_1$ & $Q\longmapsto Q'$\\
Fixed quantity & $k$ gaps & $L$ bits\\
Change & $r_0$ fewer bits & $g$ more ones\\
Ratio & $(1-\pi)^{r_0}$ & $((1-\pi)/\pi)^g$\\
Data for inversion & $P,r_0,\Delta$ & past and one initial tuple\\
Where the tests are estimated & $P$ and $Q_1$ & $Q'$ with preceding count $a-g$\\
\bottomrule
\end{tabular}
\end{center}

Write $\mathcal B$ for the union of the missed records and the
large shortenings of Proposition~\ref{prop:long}. Suppose the list
of $N_0$ candidates covers all remaining discrepancies outside the
prefix event $\mathcal A$, with excess count at least $q_0$.
Applying \eqref{eq:budget} with the given tests and with an empty list
bounds the left side of \eqref{eq:V} by
\begin{equation}\label{eq:finiteV}
 \PP(\mathcal B\cap\arctest)+w\PP(\mathcal B)
 + (3^r+1)w\left(\PP(\mathcal A)+N_0((1-\pi)/\pi)^{q_0}\right).
\end{equation}
The comparison event and the prefix exception are held fixed in
both applications. In particular, none of the error terms from a
change of word is divided by a local count probability.
More explicitly, the contribution from false positives alone is
bounded by
\begin{equation}\label{eq:false-price}
 (3^r+1)w\left[
 \mathcal L+\mathcal H+
 N_0\left(e^{\gamma(q_0+J_*)}\xi^q+
 ((1-\pi)/\pi)^{q_0}\right)\right].
\end{equation}
Indeed, a witness failing the start, duration or displacement
bounds of Lemma~\ref{lem:initial} has already been counted in
\eqref{eq:long-cost}. For the others the alternatives are the
prefix exceptions of \eqref{eq:prefix-cost} and the equal-time
replacement. All events in this calculation are measured on the
original bit space.

\begin{proof}[Proof of Theorem~\ref{thm:V}]
Use \eqref{eq:finiteV} with the list of
Lemma~\ref{lem:initial}, the event of Lemma~\ref{lem:drift}
and $q_0=\lceil c_2 n^{1/3}\rceil$. The last term is $O(wn^{-3})$,
since $r$ is bounded and the list has polynomial size. The first two terms
are $O(w\,\rate)$ by Proposition~\ref{prop:long} and
Lemma~\ref{lem:miss}. This proves \eqref{eq:V}. The estimate
\eqref{eq:proxy-law} was proved after Definition~\ref{def:proxy}.
\end{proof}

\paragraph{A logarithmic choice for the finite bounds.}
The proof admits a second choice of scales that gives a simple
constant on the false-positive side. Write $x=\log n$ and take
\[
 a_*=x^{-2},\qquad b=\lceil 10n/x^2\rceil,\qquad
 q_0=\lceil C_g x\rceil,\qquad q=\lceil C_q x\rceil .
\]
In this calculation we only need a logarithmic excess. Once
$B,T_0$ are fixed, choose $L_0$ to make $\mathcal L\le n^{-3}$.
Enlarging $D_*$ to $\lceil 3ne^{B+T_0}(1+n)^2+1\rceil$ makes this
choice independent of $S$. The bound $S\le 3n$ holds throughout
the duration window for large $n$. Choose $E_*$ as above and take
$U_0$ sufficiently large on the logarithmic scale. In particular
\[
 2^{L_0}(1+n)^2< e^{U_0-T_0},\qquad
 S e^{-U_0}/3\le e^{-T_0}.
\]
Now $N_0$ is bounded by a fixed polynomial. First increase $C_g$
until $N_0((1-\pi)/\pi)^{q_0}\le n^{-3}$, then increase $C_q$
until $N_0e^{\gamma(q_0+J_*)}\xi^q\le n^{-3}$.

The trials fit since $qb=O(n/\log n)$, while $t_1-s\gg_\alpha n$.
For \eqref{eq:beta-growth}, the upper bound on the logarithm of the
difference is $4t_1\log3/x^2+O(\log n)$, strictly below $b\log2$
since $t_1\le n$ and $4\log3<10\log2$. The two terms of
$\mathcal H$ are each at most $n^{-3}$ for large $n$. Indeed the
first has an exponential factor $\exp(-c_6 n/x^4)$, and the second
is a polynomial times $\pi^b$. Thus \eqref{eq:false-price} gives
\begin{equation}\label{eq:false-final}
 \PP((\comp\setminus\realset)\cap\arctest)
    +w\PP(\comp\setminus\realset)
 \le 5(3^r+1)w n^{-3}.
\end{equation}
This choice proves \eqref{eq:V} with the same comparison event in
both terms. Lemma~\ref{lem:drift} gives the stronger drift and exceptional-set
estimates at its original scales.

\begin{corollary}[A local estimate with observations]\label{cor:local}
Uniformly in the parameters of Theorem~\ref{thm:V},
\begin{equation*}\tag{A$^+$}\label{eq:Aplus}
 \#\{A:S_n=S,\ R_n(t),\ \arctest\}
  =w\left(N_{n,S}(t)+O_{D,\alpha,C_0}\left(
    3^{\theta n}n^{-3/2}\frac{\log^5(2+n)}{\sqrt n}\right)\right).
\end{equation*}
One may also impose, on both counts in \eqref{eq:Aplus}, any event
$F$ constant under the chosen exchanges. This includes all events
on the two reserves of length $\lfloor\alpha n/4\rfloor$.
The error bound is unchanged.
\end{corollary}
\begin{proof}
For the additional assertion intersect both $\realset$ and $\comp$
with $F$. The tested and untested disagreement probabilities can
only decrease. The proxy estimate \eqref{eq:proxy-law} still holds
by Theorem~\ref{thm:groups}, since $\comp\cap F$ is a union of
regular orbits of count $n$. It therefore suffices to treat the
case with no extra event.

The absolute difference between $\PP(\realset\cap\arctest)$ and
$w\PP(\realset)$ is at most the left sides of \eqref{eq:V} and
\eqref{eq:proxy-law} added together. For every word of the prescribed count and duration the reciprocal
of its mass is exactly
\[
  3^{\theta n}\exp\big(-(S-\rho n)\log(1-\pi)\big).
\]
The final factor is at most $(1-\pi)^{-D}$. Multiplying by this
common reciprocal gives \eqref{eq:Aplus}.
\end{proof}
The logarithmic factor comes from \eqref{eq:middle}. In particular
the relative size of the error on the scale $w3^{\theta n}n^{-3/2}$
is $O_\eta(n^{-\eta})$ for every fixed $\eta<1/2$. No assertion
of relative accuracy on an individual duration with vanishing or
unusually small record count is needed.

\begin{proof}[Proof of Theorem~\ref{thm:reserve}]
Use \eqref{eq:Aplus} with the section of $F$ at duration $S$.
Sum the absolute errors over the at most $2D+1$ choices of $S$
and use the lower bound in \eqref{eq:band}. This proves
\eqref{eq:reserve}. Taking $F$ to be the whole space gives the
probability of the cell, at least $w/2$ for large $n$. Write
$\Pr$ for the uniform word law of the theorem and $E$ for cell
success. Then
\[
 |\Pr(F\mid E)-\Pr(F)|\le
 \frac{|\Pr(F\cap E)-w\Pr(F)|+\Pr(F)|\Pr(E)-w|}{\Pr(E)}
 \ll_{D,\alpha,C_0}e_n .
\]
Taking the supremum over $F$ proves the assertion.
\end{proof}

\subsection{A tail bound uniform in the cell}\label{sec:tail}

To study the future of a selected integer we need to control its
current intercept, including the range far beyond any fixed power
of the depth.

\begin{lemma}[An event on a short interval of bits]\label{lem:local-event}
Let $\mathcal D$ depend only on a deterministic interval of at
most $\alpha n/4$ consecutive input bits. Under the hypotheses on
the tests in Theorem~\ref{thm:V}, decreasing $c$ if needed, one has
\begin{equation}\label{eq:local-event}
 \PP(\mathcal D,\ P_S=n,\ \arctest)\le 3^r w\,\PP(\mathcal D).
\end{equation}
Here the tests use the numerator of the full input string, with
either value of its first bit allowed.
\end{lemma}

\begin{proof}
Let the specified interval be $[v_0,v_1)$ and choose $j$ maximal
with $l_j\le v_1+\alpha n/4$, allowing $j=0$. Put
$a=\min(v_0,l_j)$, $u=\max(v_1,l_j)$ and write the string as
$PZQ$ with $d(P)=a$, $d(PZ)=u$. Fix $Z$ arbitrarily.
The early cuts have room for terminal segments in $P$, since
$l_j-a\le\alpha n/2$. The late cuts have room in $Q$, with
first available length at least $\alpha n/4$. These assertions
are needed only for a nonempty family of the corresponding cuts.
All early cuts see no contribution from $Q$, including when the
last cut exceeds $S$ and $Q$ is empty.

For each fixed $P$ with $s=k(P)$ we must have $k(Q)=n-s-k(Z)$.
Ignore inconsistent counts. The late tests, including this count,
cost at most $3^{r-j}\prod_{i>j}w_i$ by Lemma~\ref{lem:peel}.
In the early tests the numerator reduces to
\[
   3^{n-s}C(P)+2^a3^{n-s-k(Z)}C(Z).
\]
Apply Lemma~\ref{lem:flexible} to $P$ with preceding count zero,
later count $n-s$ and exterior $2^a3^{n-s-k(Z)}C(Z)$, extending
the two functions arbitrarily at infeasible $s$. This gives
$3^j\prod_{i\le j}w_i$ for the remaining integral. The product
holds for every $Z$, and $\mathcal D$ is determined by $Z$.
\end{proof}

\begin{proposition}[The intercept tail in a cell]\label{prop:tail}
There are $c,\delta>0$ depending only on $\alpha,C_0$ such that,
for the tests of Theorem~\ref{thm:V} with $w\ge 2^{-cn}$, uniformly
in $H\ge1$,
\begin{equation}\label{eq:tail}
 \#\{A:S_n=S,\ R_n,\ \arctest,\ h_n>H\}
   \ll_{D,\alpha,C_0} w\,3^{\theta n}n^{-3/2} H^{-\delta}.
\end{equation}
\end{proposition}
\begin{proof}
Write $u_H=\log H$. We first estimate the bit probability.
We will choose $K\ge4$ depending on $\alpha$.

For $0\le u_H\le K\log n$ enlarge the event to the union of
regular orbits meeting the record and intercept conditions,
leaving the digit tests aside. On every such orbit the intercept
is at least $1/16$ at all positive bit times, and $h(S)>H/4$,
by \eqref{eq:movement} and the bit update within each gap.
Set $R=u_H/(2\log3)$. The part with $\min L_j<-R$ has mass
$O_D(a_S^*e^{-\kappa R})$ by \eqref{eq:exact-weak}.
On the remaining part, put $b=n-S\pi$. By expanding the affine term,
\[
 h(S)\le e^{b\log3}e^{R\log3} Z_0(R,\log3).
\]
When $R+b<0$ this part is empty. Otherwise Lemma~\ref{lem:visits}
and Markov's inequality give a mass
\[
 \ll_D a_S^*(1+R)^2 e^{-u_H/2}\ll_D a_S^*e^{-u_H/4}.
\]
Theorem~\ref{thm:groups} with $A_0=8$ tests this union at cost
$O_D(w(a_n^*e^{-\delta_0 u_H}+n^{-8}))$ for some $\delta_0>0$.
The probability of irregular groups is exponentially small and is
$O(wn^{-3})$ after decreasing $c$. For this range it suffices to
take $\delta\le\min(\delta_0,1/K)$.

Now let $u_H\ge K\log n$, and set
\[
 m_0=\lfloor\alpha n/8\rfloor,\qquad
 L_{\alpha}=\lceil48/\alpha\rceil,\qquad
 b_0=u_H/(2L_{\alpha}\log3).
\]
For large $n$, $S\le3n\le L_{\alpha}m_0$. We claim that for some
$0\le i\le j\le S$,
\begin{equation}\label{eq:plunge}
 j-i\le m_0,\qquad h(i)\le S,\qquad L_j\le L_i-b_0 .
\end{equation}
If this fails, then $L_j\ge-\ell(b_0+1)$ for all
$j\le\min(S,\ell m_0)$, by induction starting at $\ell=0$.
Indeed, if the next bound fails at $j$, let $i$ be the first
time below $-\ell(b_0+1)$. It lies after $\ell m_0$, and its
overshoot is less than one. Since $i$ sets a new minimum,
\[
 h(i)=\tfrac13\sum_{a<i}\eps_a e^{V_i-V_a}\le S/3 .
\]
The pair $i,j$ would satisfy \eqref{eq:plunge}. The resulting
global barrier implies
$h(S)\le S\exp((D+L_{\alpha}(b_0+1))\log3)\le H$ for large $n$,
a contradiction.

For fixed $i$ read the next $\min(m_0,S-i)$ bits. Starting the
intercept at $S$, ask for a drop of at least $b_0$ in $L$ before
the end of this segment with the intercept at least $1/4$ up to
and including the drop. This local event contains the required
continuation by monotonicity. Its mass is $O((1+S)e^{-\kappa' b_0})$
by Corollary~\ref{cor:deep} with $a=1/4$, in $L$ units.
Lemma~\ref{lem:local-event} and a
sum over $i$ now give
\[
 \ll_{\alpha} w n^2 e^{-\sigma u_H},\qquad
 \sigma=\kappa'/(2L_{\alpha}\log3).
\]
Choose $K\ge\max(4,8/\sigma)$ and impose also $\delta\le\sigma/2$.
This gives $O(w a_n^* H^{-\delta})$ throughout. Dividing by the
common word mass in \eqref{eq:mass} proves the result.
\end{proof}

\section{Starting integers and the remaining lifetime}\label{sec:starts}

\subsection{A translated interval}

We use the notation and hypotheses of Theorem~\ref{thm:integer}.
The first free bit is the parity of $Ty$, since $y=U^n x$ is odd.

It helps to compare the fixed-depth count. For integers $Z\ge0$
and $Y\ge1$, with no starting digits or congruence prescribed,
Lemma~\ref{lem:code} gives, for every $m\ge0$,
\begin{equation}\label{eq:density-limit}
 \big|\#\mathcal P_\omega-2^{-m}Y\Lambda_{n,t}(D)\big|
 \le \sum_{S\in\mathcal S_n(D)}N_{n,S}(t).
\end{equation}
Indeed, appending the terminal one and $\omega$ to a selected
input string gives one residue class modulo $2^{S+1+m}$. Each
class contributes an error of at most one. Distinct selected
strings have disjoint classes since the $n$th odd return has
a unique time. This proves the natural density formula by letting
$Y\to\infty$ with $n,m$ fixed, uniformly in the translation.
For $Y=3^n$ and growing $n$, even at $m=0$ the bound on the
right of \eqref{eq:density-limit} has the order of the main term.
We need the local estimate of Section~\ref{sec:align} to resolve
this range.

\begin{proof}[Proof of Theorem~\ref{thm:integer}]
We give the fixed-duration estimate first. This permits a
different starting condition for each $S$ in a later application.
Set $N=2^S$, $p=m+1$, $K=3^h2^p$. Lemma~\ref{lem:code} combines
the odd parity of $y$ and the next $m$ bits into one odd class
$y\equiv d\bmod 2^p$. For a fixed input string counted by
$N_{n,S}(t)$ write
\[
 x=x_0+jN,\qquad y=y_0+j3^n,\qquad
 0<x_0<N,\qquad Ny_0=3^nx_0+C(A).
\]
Here $x_0$ realizes the input bits alone. Its output $y_0$ may be
even. The imposed terminal class makes the selected duration
exactly $S$, since the input has $n$ ones.

For a fixed integer $j\ge0$ let
$J_j=[0,1)\cap[Z/N-j,(Z+Y)/N-j)$. The conditions on
$x_0/N\in J_j$, $x_0\equiv a-jN\bmod 3^h$ and
$y_0\equiv d-j3^n\bmod 2^p$ reduce to one interval in the last
coordinate of \eqref{eq:cell}. Indeed, put
$r=[-3^{-n-h}C(A)]_{2^{S+p}}$ and write
$3^h r=x_0+N l$, $0\le l<K$. Then
\[
 \Theta_{n+h,S+p}(C(A))=\frac{l+x_0/N}{K},\qquad
 x_0+Nl\equiv0\bmod 3^h,\qquad y_0+3^n l\equiv0\bmod 2^p .
\]
Consequently $l$ must be $j-N^{-1}a\bmod 3^h$ and
$j-3^{-n}d\bmod 2^p$. Conversely these congruences impose the
desired classes on $x_0$ and $y_0$. For $h=0$ the first congruence is vacuous.
Together they determine a single $l=l_j$ in $[0,K)$, independently of the word. Thus we test
the half-open interval $(l_j+J_j)/K$. Each internal digit block is
unchanged by $jN$ and gives an interval of width $2^{-q_i}$.
The combined volume is
\[
 w_j=\frac{|J_j|}{K2^Q},\qquad
 W_S=\sum_j w_j=\frac{Y}{N K2^Q}.
\]
The terminal cut has supporting endpoint $S$. For $v\le1$ all
indices fit \eqref{eq:cell} with $C_0=4$ for large $n$.

Take $c$ common to Corollary~\ref{cor:local} and
Proposition~\ref{prop:tail}, and $0<v<\min(1,c/2)$.
For a nonempty piece with $w_j<2^{-cn}$ enlarge just the last
interval until the volume is $2^{-cn}$. This is possible since
$K2^Q\le2^{vn}$. The enlarged count and the original expected
count are both $O(2^{-cn}B_n^*)$, using
Theorem~\ref{thm:band} at $t=0$. The enlarged tail count costs
$O(2^{-cn}B_n^*H^{-\delta})$. Even charging this allowance to
every piece gives
\[
 \frac{(Y/N+2)2^{-cn}}{W_S}
 \le (1+2N/Y)K2^Q2^{-cn}\ll_D 2^{-(c-v)n}
\]
by \eqref{eq:precision}. Summing over $j$ now gives, with
$\mathcal P_{\omega,S}=\{x\in\mathcal P_\omega:S_n(x)=S\}$,
\begin{align}
 \#\mathcal P_{\omega,S}
    &=W_S\big(N_{n,S}(t)+O_{D,\alpha}(B_n^*e_n)\big),
       \label{eq:one-time}\\
 \#\{x\in\mathcal P_{\omega,S}:h_n(x)>H\}
    &\ll_{D,\alpha} W_S B_n^* H^{-\delta}.\label{eq:one-high}
\end{align}
The two fixed-duration estimates hold for the whole range
$0\le t\le1/3$. For \eqref{eq:one-high} we used the inclusion
$R_n(t)\subseteq R_n$ in Proposition~\ref{prop:tail}. Only now restrict to
$t\le t_0$. The duration sets are disjoint. For a common starting condition,
$W_S$ varies by a factor at most $2^{2D}$ across the band.
Summing and applying \eqref{eq:band} proves both assertions.
In particular the denominator in \eqref{eq:conditional-tail} may
include the full future prescription.
\end{proof}

\begin{corollary}[Conditioning on future strings]\label{cor:fair}
Assume \eqref{eq:precision}. Let $\Pr$ denote the uniform law on
$\mathcal P$ and $\Pr_0$ the fair product law on the first $m$ free
bits. For arbitrary events $E,F$ on these bits with $\Pr_0(F)>0$,
we have $\Pr(F)>0$ for large $n$ and, uniformly even when the events
depend on $n$,
\begin{equation}\label{eq:fair}
 \Pr(E\mid F)=\Pr_0(E\mid F)\big(1+O_{D,\alpha}(e_n)\big),\qquad
 \Pr(h_n>H\mid F)\ll_{D,\alpha} H^{-\delta}\quad (H\ge1).
\end{equation}
In particular $\Pr(E)\le2\Pr_0(E)$ and $\#\mathcal P\ge 2^m$ for
large $n$. All these conclusions hold also for starting conditions
varying with $S$, provided each request satisfies \eqref{eq:precision}
and the spacing requirements of Section~\ref{sec:results}
(including the upper bound on each $b_i$ for the entire band),
and $Y/(2^S3^h2^Q)$ is constant across the band.
\end{corollary}
\begin{proof}
For fixed starting conditions sum \eqref{eq:Iplus} over the
strings in $F$ and in $E\cap F$ and divide. Summing the tail counts over $F$ and dividing by the
number of starts in $F$ gives the last estimate. For varying conditions, first sum \eqref{eq:one-time}
and \eqref{eq:one-high} across durations with their common weight
and use \eqref{eq:band}. This gives the same relative precision for
each string and the same tail bound. Every singleton occurs, giving
the cardinality assertion.
\end{proof}

\subsection{Two consequences for the orbit}

We prove Theorem~\ref{thm:orbits} also for the varying starting
conditions of Corollary~\ref{cor:fair}.

We first work in shortcut time. For fair bits $\xi_i$ let
$Z_0=z\ge0$ and $Z_{i+1}=(3^{\xi_i}Z_i+\xi_i)/2$.
Write $L_r$ for $Z_i\ge1/4$ at every $1\le i\le r$.

\begin{lemma}[Survival under fair bits]\label{lem:killed}
There is an absolute $\gamma>0$ such that
$\Pr_z(L_r)\le e^{-\gamma(r-32)}(2^{40}+\sqrt z)$.
\end{lemma}
\begin{proof}
The bounds $\sqrt{(3z+1)/2}\le1.23\sqrt z+1$ and
$\sqrt{z/2}\le0.71\sqrt z$ give
$\mathbb E_z\sqrt{Z_1}\le0.98\sqrt z+1$.
Iteration gives $\mathbb E_z\sqrt{Z_r}\le0.98\sqrt z+50$
for $r\ge1$. Put $F(z)=2^{40}+\sqrt z$ and $r_0=1-2^{-40}$.
If $\sqrt z\le3000$, the string of 32 zeros kills the process,
so the constant part of $F$ loses at least $2^8$ in expectation.
If $\sqrt z>3000$, the drift of the square root alone suffices.
In both cases
\[
 \mathbb E_z[\one_{L_{32}} F(Z_{32})]\le r_0 F(z).
\]
Iterate over complete blocks and discard the final incomplete
block, with $\gamma=-(\log r_0)/32$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orbits}]
By Lemma~\ref{lem:prefix}, a record at any depth at least $n+k$
forces a record at $n+k$, giving the equality in \eqref{eq:life}.
First take $k-1\le m$. A record at $n+k$ implies survival above
$1/4$ at all positive shortcut times up to that depth. Starting
at $y$, at least $k$ more bits are read. The first is one. For
$h_n(x)\le H$, $H\ge1$, it gives an intercept at most $2H$.
By monotonicity the next $k-1$ bits must therefore survive from
the deterministic initial state $2H$. Applying
\eqref{eq:conditional-tail} with the empty string, then
Corollary~\ref{cor:fair} and Lemma~\ref{lem:killed}, bounds the
probability by
\[
 \ll H^{-\delta}+e^{-\gamma(k-33)}(2^{40}+\sqrt{2H}).
\]
Take $H=e^{\gamma k/2}$. This uses no independence between
$h_n(x)$ and the free bits. If $k>m+1$ apply the estimate at
$m+1$ and use inheritance once more.

For \eqref{eq:fall} let
\[
 \beta=\tfrac12(\rho+\eta+1+\sigma/2),\qquad
 \rho+\eta<\beta<1+\sigma/2\le2 .
\]
Fix $1\le j\le k$. Discard $x<2^j$ and $h_n(x)>2^j$.
Their probabilities are at most $2^{j-m}\le2^{-(\sigma-1)j}$
and $O(2^{-\delta j})$, respectively, by Corollary~\ref{cor:fair}.
Here $\sigma>1$ since $\rho>3/2$. For the remaining starts,
$y\le(2^D+1)x$.

Suppose the next $j$ gaps have total duration less than $\beta j$.
Put $u=\lfloor\beta j\rfloor$, $l=\min(u,m)$ and let $B$ be the
number of ones among the first $l$ free bits. There are at least
$j$ ones in the first $u$ free bits, including the odd bit at the
$j$th return and excluding the odd bit at $y$. Even if all $u-l$
unobserved bits are ones, this requires $B+u-l\ge j$, hence
\[
 B-l/2\ge j-u+l/2
 \ge \min(1-\beta/2,\,1-\beta+\sigma/2)j .
\]
For the last inequality use $l=u$ or $l=m\ge\sigma j$.
The minimum is positive. Under fair bits this costs
$O(e^{-c_{\eta,\sigma} j})$ by the binomial tail bound, since
$l\le 2j$. Corollary~\ref{cor:fair} transfers this estimate to
$\mathcal P$. We have only used the distribution of the $l$
observed bits.

Otherwise the next multiplier is at most $2^{-(\beta-\rho)j}$
and the added intercept is at most $(3/2)^j-1$, by iterating the
one-gap bound. Hence
\[
 U^j y/x\le (2^D+1)2^{-(\beta-\rho)j}+(3/4)^j
             \le(2^D+2)2^{-(\beta-\rho)j}.
\]
This is less than $2^{-\eta j}$ for all sufficiently large $j$.
Increasing the constant to cover the finitely many smaller $j$
and summing the exponential bounds for $J\le j\le k$ gives
\eqref{eq:fall}.
\end{proof}

\section{Energy of the least representatives}\label{sec:energy}

\subsection{Truncation and the leading coefficient}

For an odd positive integer $x$ define
\[
 f_n(x)=\log(1+g_n(x)/x).
\]
If $g_{n+1}(x)>0$, apply Lemma~\ref{lem:prefix} at that threshold
to obtain $g_n(x)\ge g_{n+1}(x)$. The inequality also holds when
$g_{n+1}(x)=0$, so $f_n(x)$ too is nonincreasing in $n\ge1$.
For $n\ge1$ put
\[
 \Gamma_{n,S}=\sum_{A:S_n=S}g_n(A),\qquad
 C_n(D)=\sum_{S\in\mathcal S_n(D)}\frac{\Gamma_{n,S}}{2^{S+1}} .
\]
Here the sum is over gap words of length $n$, with $g_n(A)$ the
common margin of all realizations. For a specified list of durations,
the coefficient $C_n(D)$ is a finite rational sum computable by
Lemma~\ref{lem:bell} without inspecting the subsequent orbits.
Let $\mathcal B_{n,l}$ be the set of $X=X(A)$ for words in $R_n$
with $S=S_n\in\mathcal S_n(D)$ and $X\ge 2^{S-l}$.

\begin{theorem}[Truncated energy and loss]\label{thm:energy}
There are $a,b>0$ such that for fixed $D\ge D_0$,
$C_n(D)\asymp_D\lambda^n n^{-3/2}$, and uniformly for integers
$0\le l\le an$,
\begin{align}
 \sum_{X\in\mathcal B_{n,l}} f_n(X)
   &=(l+1)(\log 2)\,C_n(D)\big(1+O_D(e_n)\big),
     \label{eq:energy}\\
 \sum_{\substack{X\in\mathcal B_{n,l}\\g_n(X)\ge t_0,\ g_{n+1}(X)=0}}
       f_n(X)&\gg_D (l+1)\lambda^n n^{-3/2}.\label{eq:loss}
\end{align}
For $k\ge1$ with $l+k\le an$ one also has
\begin{equation}\label{eq:delay}
 \sum_{X\in\mathcal B_{n,l}}f_{n+k}(X)
 \ \le\!\!\!\!\sum_{\substack{X\in\mathcal B_{n,l}\\R_{n+k}(0;X)}}\!\!\!\! f_n(X)
 \ \ll_D e^{-bk}(l+1)\lambda^n n^{-3/2}.
\end{equation}
\end{theorem}

\begin{proof}
First, $t_0N_{n,S}(t_0)\le\Gamma_{n,S}\le N_{n,S}(0)/3$, so
\eqref{eq:band} gives the stated order of the coefficient. Fix
$\alpha=1/8$ in Section~\ref{sec:starts} and take
$a=\min(1/2,v/2)$. For each $S$ the least representatives lie in
$[1,2^{S+1})$ by Lemma~\ref{lem:code}. Partition the retained part of
this range into the $l+1$ shells under consideration,
\[
 [L,2L),\qquad L=2^{S-j},\qquad 0\le j\le l,
\]
leaving out $X<2^{S-l}$. For a fixed $j$ the starting intervals
vary with $S$. Their weights $W_S$ in \eqref{eq:one-time} for
the empty string are all $w_j=2^{-j-1}$. There are no internal
digits or ternary conditions here. The cost in \eqref{eq:precision}
for $m$ free bits on a shell is at most $D+j+m+1$, so $j+m\le an$
suffices for large $n$. Any additional fixed number of bits can
also be afforded.

We prove \eqref{eq:energy} for one shell and one duration before
summing. For $1\le X<2^{S+1}$ let $d_X=g_n(X)$ if $X$ is a least
record representative of duration $S$ and let $d_X=0$ otherwise.
For every integer $L\le A\le 2L$ the interval $[0,A)$ is also
within budget. Apply \eqref{eq:one-time} to it with the empty
string and sum the threshold counts over $0<t\le1/3$ by integrating
in $t$. These are finite step functions. With
$\mu=\Gamma_{n,S}/2^{S+1}$ this gives
\[
 \left|\sum_{1\le X<A}d_X-A\mu\right|
       \ll_D \frac{A}{2^{S+1}}B_n^* e_n .
\]
Subtract the same estimate at $A=L$. Even for a prefix of length
one this bounds $\left|\sum_{L\le X<A}(d_X-\mu)\right|$ by
$O_D(LB_n^* e_n/2^{S+1})$.

Now $q_X=\log(X+1)-\log X$ is positive, decreasing and at most
$1/L$ on the shell. Summation by parts, or integration over the
initial segments $\{X:q_X\ge t\}$ for $t>0$, gives
\[
 \sum_{L\le X<2L}d_Xq_X
    =(\log 2)\mu+O_D\big(2^{-S-1}B_n^* e_n\big).
\]
Both $d_Xq_X$ and $\log(1+d_X/X)$ lie between
$d_X/(X+1)$ and $d_X/X$. Thus replacing the former by the latter
costs at most $1/L$ times the former. As $S\ge n$ for large $n$
and $j\le n/2$, this is absorbed by the displayed error using
$\Gamma_{n,S}\ll_D B_n^*$. Summing over $S$ and $j$ proves
\eqref{eq:energy}.

For \eqref{eq:loss} fix $j$ and combine the durations at threshold
$t_0$. Choose $H\ge1$ so large that \eqref{eq:conditional-tail}
in the varying-interval version excludes at most half the starts
in any given future string. Fix $p\ge1$ with $2^p>8H$. Among the
starts with the next $p$ free bits zero, at least
$\gg_D w_j2^{-p} B_n^*$ have $h_n(X)\le H$, by
\eqref{eq:one-time} and \eqref{eq:band}. The forced odd bit at
$y$ takes the intercept to at most $2H$. The following $p$ zeros
then reduce it below $1/4$ no later than the next odd return.
Consequently $g_{n+1}(X)=0$ for these starts. Each contributes
$f_n(X)\ge t_0/(X+1)\gg_D 2^j3^{-n}$. Sum over the shells.

For \eqref{eq:delay} use threshold zero and the same grouping by
$j$. Take $m=k$ so the lifetime bound has exponent $-bk$.
Equations \eqref{eq:one-time}, \eqref{eq:band} and
\eqref{eq:life} bound the number of survivors in the shell by
$O_D(e^{-bk}w_j B_n^*)$. Since $f_n(X)\ll_D 2^j3^{-n}$ there,
the second inequality follows. The first follows from
monotonicity and vanishing off the later record set.
\end{proof}
\subsection{One full ternary period}

Use the least positive odd endpoint in each class modulo $3^n$.
The total logarithmic increment on this period is
\[
 A_n=\sum_{\substack{1\le y<2\cdot3^n\\ y\ {\rm odd}}}
       \log\frac{y-H_{n-1}(y)}{y-H_n(y)} .
\]
Let $\mathcal O_n$ be the set of least positive representatives
of all record words of length $n$, with no duration cutoff.
The set is finite by the next proposition.

\begin{proposition}[The full period]\label{prop:period}
For every $n\ge1$,
\begin{equation}\label{eq:period}
 A_n=\sum_{X\in\mathcal O_n} f_n(X).
\end{equation}
For all sufficiently large $n$,
\begin{equation}\label{eq:full-loss}
 A_n-\log(4/3)\gg \lambda^n n^{-1/2},\qquad
 \sum_{X\in\mathcal O_n}\big(f_n(X)-f_{n+1}(X)\big)
      \gg \lambda^n n^{-1/2}.
\end{equation}
\end{proposition}

\begin{proof}
Every odd $y$ satisfies $H_n(y)<y$ by attainment and the affine
formula. At a positive increment the unique winning history has
length $n$. Its start $x$ satisfies
\[
 y-H_n(y)=3^n2^{-S}x,\qquad
 y-H_{n-1}(y)=3^n2^{-S}(x+g_n(x)).
\]
For this history $y<2\cdot3^n$ implies $x<2^{S+1}$.
Conversely, if $x<2^{S+1}$ but $y\ge2\cdot3^n$, then
$z=y-2\cdot3^n$ is positive and odd, and
$H_n(z)=H_n(y)=y-3^n2^{-S}x>z$, a contradiction. This identifies the positive
rows with $\mathcal O_n$ and proves \eqref{eq:period}.

The row at $y=1$ contributes $\log(4/3)$. Indeed each step
contributes at most $\log(4/3)$ to the accumulated sum in
Section~\ref{sec:history}, with equality throughout the orbit of
$1$. This gives $H_n(1)=1-(3/4)^n$ and the corresponding start
is $1$. It lies outside the shells above for large $n$.
Fix one $D\ge D_0$ and take $l=\lfloor an\rfloor$ in
\eqref{eq:loss}. The indicated starts contribute their full
$f_n(X)$ both to the excess over the fixed row and to the loss
on $\mathcal O_n$. All remaining contributions to each quantity
are nonnegative.
\end{proof}

The coefficient in the truncated energy estimate \eqref{eq:energy}
belongs to the same depth as the sum it estimates. We obtain no
limiting constant for its normalization. Over a full period,
\eqref{eq:full-loss} controls the loss on representatives already
present at depth $n$. A comparison of consecutive totals also
requires an upper bound for the contribution of representatives
entering at depth $n+1$.

\section*{Formal verification and reproducibility}

The Lean~4 project covers all 44 numbered statements in
Sections~\ref{sec:results}--\ref{sec:energy}. A single result may
combine several Lean theorems or follow by specialization from a
more general statement. Conversely, the theorem
\texttt{Collatz.B2.records} gives Theorems~\ref{thm:integer}--\ref{thm:orbits}
and~\ref{thm:energy} with a common choice of the band and margin
thresholds. The project uses the local ballot estimates from the
formalization of \cite{D} and the parity code, geometric gap law
and conditional block estimate from that of \cite{B}.

Lean proves that the finite recursion for $H_n$ bounds the
intercept of every inverse history of at most $n$ steps and that
some history attains this bound at each odd endpoint. It identifies
the gaps with the actual valuations along the accelerated orbit.
For any additional test on the input bits, counting lists of gaps
gives the same result as counting bit strings. Each word is counted
once, independently of the number of integer lifts. For
Theorem~\ref{thm:integer} the proof partitions $\mathcal P$ by
duration and counts the starts in each part with prescribed
future string $\omega$. Theorem~\ref{thm:orbits} uses the uniform
distribution on the whole of $\mathcal P$, before any future
string is prescribed.

The written and formal proofs sometimes take different routes.
In Lemma~\ref{lem:miss} and Proposition~\ref{prop:tail} we compare
intercepts at corresponding gap endpoints. Lean compares the paths at
shortcut times, starting an auxiliary trajectory at intercept
$1/8$ as allowed by Theorem~\ref{lem:weak}. In the tail estimate
the time-zero term in the occupation sum absorbs the extra $G/8$.
The original history starts at intercept zero. Lean proves the bound of
Lemma~\ref{lem:offset} with the factor $n/\beta_\ell$ for either
sign of $r_0$, as well as the uniform bound used in the subsequent
count. At the second replacement the proof enlarges the image
to all strings with the prescribed count that pass the transformed
tests. The product measure gives a bound for the mass of this
enlarged set even though the choice of competitor may depend
on the original word.
The formal proof of \eqref{eq:V} uses the logarithmic choice of
parameters in Section~\ref{sec:align}. The stronger cube-root
drift estimate of Lemma~\ref{lem:drift} is verified separately.

As in \cite{B}, the Lean proofs take two external Diophantine
theorems as explicit inputs where needed. The first,
\texttt{Schlickewei23}, is a two-dimensional special case of
Schlickewei's Subspace Theorem at the real, $2$-adic and
$3$-adic places~\cite[Theorem 2.3]{bilu}. The second, \texttt{BLS},
is the logarithmic lower bound of Bondareva, Luchin and
Salikhov~\cite[Theorem 1]{bls}. The project accompanying \cite{B}
formalizes both statements and proves the reductions used here.
The two theorems themselves remain external. Neither is needed
for Theorems~\ref{thm:band} and~\ref{lem:weak}, Lemma~\ref{lem:drift}
or the exact identity in Proposition~\ref{prop:period}.

The project fixes Lean~4.36.0 and Mathlib~v4.36.0. The file
\texttt{verification.md} links each numbered statement to the
corresponding Lean declarations and records the hypotheses and
differences in proofs and normalizations. The build and audit
commands are in \texttt{README.md}. The axiom audit permits only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
Since this audit does not detect hypotheses passed as arguments,
a separate check inspects the premises of 51 analytic theorems
and compares the definitions of the two inputs with their
expanded formulas. It takes human judgment to check that the
formal statements express the results of the paper and that
the two inputs agree with the cited theorems. Separate Python
scripts reproduce the finite checks.

\section*{Use of artificial intelligence}

Yakun Wang initiated and directed the project, contributed preliminary
mathematical ideas and provided feedback throughout. The core approach
and several of the main results emerged through discussions between
the author and OpenAI's GPT models. The models substantially extended
the initial arguments, developed and drafted the mathematical proofs,
formalized the results in Lean, and prepared and revised the manuscript.
The Lean verification of the main results uses the two external
Diophantine theorems specified above. The author has not
independently checked every step of the informal proofs.

\end{document}